\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Chaos, KAM vortex tubes, and transverse heteroclinic geometry in the equal-parameter ABC flow},pdfauthor={Julius Chandler}}
\newcommand{\leanrepo}{\url{https://github.com/xttglobal/abc-flow-chaos-vortex-tubes}}
\newcommand{\leanfile}[2]{\href{https://github.com/xttglobal/abc-flow-chaos-vortex-tubes/blob/main/#1}{#2}}

\theoremstyle{plain}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremAone}{Theorem A.1}
\newtheorem*{theoremAtwo}{Theorem A.2}
\newtheorem*{theoremAthree}{Theorem A.3}
\newtheorem*{theoremBone}{Theorem B.1}
\newtheorem*{theoremBtwo}{Theorem B.2}
\newtheorem*{theoremBthree}{Theorem B.3}
\newtheorem*{theoremCone}{Theorem C.1}
\newtheorem*{manifoldlemma}{Endpoint-manifold lemma}
\newtheorem*{proposition*}{Proposition}

\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\begin{document}

\title[Chaos, KAM vortex tubes, and heteroclinic geometry in the ABC flow]{Chaos, KAM vortex tubes, and transverse heteroclinic geometry in the equal-parameter ABC flow}
\author{Julius Chandler}
\address{XTT, Dubai, United Arab Emirates}
\email{contact@xtt.com}
\urladdr{https://orcid.org/0009-0002-4023-0380}
\renewcommand{\urladdrname}{{\itshape ORCID}}
\thanks{The results, proofs and Lean formalisation in this paper were produced by AI systems in research directed by the author at XTT}
\date{10 December 2026}

\begin{abstract}
For the ABC flow at $A=B=C=1$, we rigorously establish hyperbolic chaos,
stable KAM vortex tubes, and transverse heteroclinic geometry. We construct
a uniformly hyperbolic Cantor horseshoe whose induced first-return map
is conjugate to the two-sided binary shift. The physical flow has
topological entropy greater than $0.01313142$ and exponentially many
geometrically distinct periodic streamlines, with lower growth rate
greater than $0.00887226$; every periodic symbolic itinerary has nonzero
lattice displacement. Around two specified elliptic periodic cores,
we prove positive-volume families of invariant analytic tori, orbital
Lyapunov stability, and time-preserving conjugacy to Diophantine linear
flows with certified nonzero mean velocities. Nonlinear twist is
certified in coordinates adapted to the preserved section flux. We also
prove that 24 explicit heteroclinic trajectories are transverse
intersections of actual analytic stable and unstable manifolds, with
a uniform short-arc angle bound and sharp bounds at specified sample
points. Covering relations and derivative cones, flux-normalized KAM
analysis, and scalar manifold-normal comparison provide the three
proofs.
A Lean proof release accompanies the exact certificates and
quantitative conclusions.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction and main results}\label{introduction}

The equal-parameter ABC flow is a classical example in which numerical
streamline geometry suggests both complicated motion and organized vortex
structures. The mathematical task is to establish those structures for the
specific field $A=B=C=1$, with the physical flow and its actual invariant
manifolds as the objects of the conclusions. We prove three complementary
results: uniformly hyperbolic symbolic dynamics, stable KAM vortex tubes,
and transverse heteroclinic connections between equilibria.

Chaos is the leading result. We construct a Cantor horseshoe whose induced
first-return map is conjugate to the full two-sided binary shift, and obtain
explicit entropy and periodic-streamline growth bounds in physical time.
The regular-motion result establishes positive-volume families of analytic
invariant tori around two certified periodic cores. The equilibrium result
establishes transversality and quantitative angles for a network of 24
explicit heteroclinic trajectories. These are results for the same fixed
vector field; no small-parameter perturbation is used to replace that field
by a nearby integrable model.

\subsection{Three principal results}\label{main-results}

Let $\varphi_t$ be the physical flow of
\[
u(x,y,z)=(\sin z+\cos y,\;\sin x+\cos z,\;\sin y+\cos x)
\]
on $\mathbb T^3=(\mathbb R/2\pi\mathbb Z)^3$. Entropy is measured by the
time-one map and uses natural logarithms. The following statements collect
the principal conclusions; their exact domains, quantitative specifications
and proofs are given in the indicated sections.

\begin{theoremA}[hyperbolic chaos and physical-time complexity]
There is a nonempty compact Cantor set in a transverse section whose actual
induced first-return map is conjugate to the two-sided shift on two symbols.
Its compact invariant flow tube is uniformly hyperbolic, with one stable
direction, the flow direction, and one unstable direction. In particular,
\[
h_{\mathrm{top}}(\varphi_1)>0.01313142.
\]
The construction supplies exponentially many geometrically distinct periodic
streamlines with lower exponential growth rate in physical time greater
than $0.00887226$. Every periodic symbolic itinerary has nonzero lattice
displacement on the universal cover. There is also a probability measure
supported on the constructed full-section flow tube, invariant and ergodic for the
real flow, whose time-one metric entropy is greater than $0.01313139$.
Theorems A.1--A.3 in Section~\ref{chaos} give the precise versions of
these conclusions.
\end{theoremA}

\begin{theoremB}[stable KAM vortex tubes and ballistic regular motion]
The two periodic cores identified in Theorem B.3 have the following
property. Every sufficiently small neighborhood of either core contains a
Cantor family of pairwise disjoint, flow-invariant, embedded real-analytic
two-tori. Each torus bounds a solid-torus neighborhood of the core, and
the union of the tori has positive three-dimensional Lebesgue measure.
On each torus the physical flow is analytically conjugate, preserving
time, to a linear flow with Diophantine frequency ratio. Each core is
orbitally Lyapunov stable. Trajectories on all sufficiently small members
of the families have certified nonzero mean velocities on the universal
cover. Theorem B.1 specifies these velocities; Theorem B.3 gives
the exact isolation, periods and spectra of the two cores. The proof is in
Section~\ref{kam}.
\end{theoremB}

\begin{theoremC}[quantitative transverse heteroclinic geometry]
The 24 explicit trajectories specified in Theorem C.1 and
Appendix~\ref{app-connections} are distinct complete heteroclinic
trajectories. Along every interior point the two-dimensional analytic
unstable manifold of the initial equilibrium and the two-dimensional
analytic stable manifold of the final equilibrium meet transversely.
There are twelve short and twelve long trajectories; the affine torus
symmetry group has order 24 and acts transitively on each class, with
stabilizer of order two. Along every short trajectory the acute dihedral
angle satisfies
\[
\sin\theta\geq\frac{\sqrt2}{4}.
\]
Sharp certified angle intervals, approximately $77.69173079$ degrees
on a short trajectory and $15.26729644$ degrees on a long one, hold
at the exact rational sample parameters in Theorem C.1. The conclusions
also hold for lifted trajectories with their corresponding lifted
endpoints. The proof is in Section~\ref{heteroclinic}.
\end{theoremC}

The three results establish complementary structures in the same flow.
The horseshoe construction uses covering relations and derivative cones;
the KAM conclusion requires nonlinear twist in the preserved flux
coordinates; the heteroclinic conclusion follows from the evolution of
the actual manifold normals. In particular, the proof of Theorem A
does not use Theorem C, and Theorem B is an independent conclusion about
regular motion. We do not assert a complete decomposition of the torus
or a connection between the specified heteroclinic network and the
constructed horseshoe.

The scope of the quantitative statements matters. The horseshoe theorem
does not assert local maximality. The periodic-streamline count is a
lower bound, rather than an asymptotic formula. The KAM tube sizes are
qualitative: no positive numerical radius or lower volume bound is
claimed. The sharp heteroclinic angles are sample values, rather than
minima over entire connections. Ergodicity concerns the probability in
Theorem A, rather than ambient volume; no fast-dynamo conclusion follows.

\subsection{Relation to previous work}\label{prior-work}

The ABC family is the analytic, divergence-free Beltrami field
\[
u_{A,B,C}(x,y,z)=(A\sin z+C\cos y,\ B\sin x+A\cos z,\ C\sin y+B\cos x).
\]
It goes back to Arnold~\cite{ref26}, H\'enon~\cite{ref27} and
Childress~\cite{ref28}.
Dombre--Frisch--Greene--H\'enon--Mehr--Soward~\cite{ref1} studied its streamline
geometry analytically and numerically, including stagnation points,
heteroclinic structures, and the equal-parameter case. That case is not
a small perturbation of an integrable member of the family. Chicone's
perturbative ABC-chaos results~\cite{ref2} concern other parameter regimes, as do
the invariant-torus and Melnikov results of Huang--Zhao--Dai~\cite{ref3},
with one small coefficient,
and the averaging results of Szumi\'nski--Llibre~\cite{ref4} near the integrable
coordinate-axis limits, which give periodic orbits and $C^1$
non-integrability there.
Xin--Yu--Zlato\v{s}~\cite[\S1]{ref5} identify rigorous chaotic-orbit
construction for the 1--1--1 flow as an open problem, and discuss the
lack of a rigorous vortex-tube existence proof near periodic trajectories.
They prove axis-directed ballistic periodic trajectories~\cite[Theorem~1.1]{ref5}.
In the near-integrable regime $0<A\ll1$, $B=C=1$,
McMillen--Xin--Yu--Zlato\v{s}~\cite{ref6} prove ballistic spiral and edge
orbits and remark that tubes of ballistic orbits remained unproved even in
the KAM region; Breden--Lessard~\cite{ref7} subsequently validated
ballistic ABC trajectories. Peter Graham~\cite{ref8} independently proved
the existence of a vortex tube for the 1--1--1 flow in a preprint posted
on 9~November 2026: two independent interval-arithmetic computations
(CAPD and Arb) certify an elliptic periodic orbit with
nonzero twist, P\"oschel's KAM theorem~\cite{ref30} then gives invariant
curves of the return map with a Lipschitz label, and a Lean-checked
deduction takes Zlato\v{s}'s~\cite{ref29} and P\"oschel's theorems as
cited inputs. He
applies it to show that KPP fronts speed up linearly in every direction.
We obtained the results of this paper independently of~\cite{ref8}; their
proofs, with the Lean verification, were complete on 1~October 2026.

Theorem A establishes a specific hyperbolic invariant set and quantitative
complexity for this fixed field. Abstract constructions of chaotic steady
Euler flows include Etnyre--Ghrist~\cite{ref11} and
Berger--Florio--Peralta-Salas~\cite{ref12};
Enciso--Peralta-Salas--Romaniega~\cite{ref13} obtain horseshoes for typical Beltrami
fields. Non-integrability of the equal-parameter ABC field was studied
by Ziglin~\cite{ref9} and Maciejewski--Przybylska~\cite{ref10}. The hyperbolic-set and entropy
conclusions here are separate dynamical statements.

Theorem B concerns the two precisely isolated cores of
Section~\ref{b-data}, with quantitative Floquet, twist and velocity data.
Its main step beyond the linear Floquet data is nonlinear stability: linear ellipticity
alone does not supply enclosing invariant circles. For validated-jet
and KAM methods, see Kapela--Sim\'o~\cite{ref21}, Wilczak--Barrio~\cite{ref22}, and
Figueras--Haro--Luque~\cite{ref23}. The suspension argument further identifies
embedded physical tori, positive volume, orbital stability, and
conjugacies that preserve physical time. Huang--Zhao--Dai~\cite{ref3}
give conditions for the persistence of invariant tori in their
near-integrable regime.

At $A=B=C=1$, core~i is the periodic orbit of Xin--Yu--Zlato\v{s}: it
starts on their segment $\{(-\pi/2,0,a)\}$ and closes with their
displacement $2\pi(1,0,0)$, and its existence is
theirs~\cite[Theorem~1.1 and \S2]{ref5}. Their argument does not locate
$a$; Theorem B.3 isolates it. Graham~\cite{ref8} certified the same orbit
up to symmetry and proved a positive-measure tube around it. His orbit is
the image of core~i under the flow symmetry
$(x,y,z)\mapsto(-y,\pi-z,\pi+x)$, which belongs to the group of
\S\,\ref{c-symmetry}: numerically this image crosses $z=0$ within
$10^{-12}$ of the centre of the square in which his fixed point is
unique~\cite[\S3]{ref8}, and his period and trace enclosures agree with
ours. His Arb twist value $0.2953084192\ldots$~\cite[\S3]{ref8},
multiplied by $\pi^3/2$, is $4.5782072763$, inside our interval for
$\gamma$ in \S\,\ref{b-cubic}. The factor $\pi^3$ converts the scaled
flux form to physical flux, and the factor $2$ converts his complex
coordinate, in which $|w|<r$ has area $2\pi r^2$, to ours. The two
computations are independent, so each cross-checks the other. For
core~i, Theorem B adds to~\cite{ref8} the Lean-checked KAM step with
kernel-checked enclosures (Section~\ref{verification}), the
time-preserving conjugacies and the velocity bounds; orbital stability of
core~i also follows from Graham's invariant curves by the argument of
\S\,\ref{b-volume-stability}. Core~ii, the horseshoe and entropy results
of Theorem A, and the transverse heteroclinic network of Theorem C are
not covered by these works.

Theorem C quantifies how actual invariant manifolds meet along a
specified equilibrium network. Dombre et al.~\cite{ref1} already observed
that the stagnation points of ABC flows, when they occur, are connected
by a web of heteroclinic streamlines, and the line connections used here
follow by direct substitution (\S\,\ref{c-line}). What Theorem C adds is
the transversality of the actual analytic stable and unstable manifolds
along all 24 trajectories, with the uniform and sample angle bounds.
Didov--Uleysky~\cite{ref24} derived stationary-point
coordinates, bifurcation conditions and spectral formulas. For rigorous
connecting-orbit methods, Murray--Mireles James~\cite{ref25} combine Fourier--Taylor
manifold parameterizations with Chebyshev boundary-value validation
for connections between periodic orbits in Lorenz and Hill systems.
Here an exact line trajectory permits a scalar normal-direction
equation; analytic cones and exact polynomial comparisons establish
manifold transversality throughout each connection.

\subsection{Proof organization}\label{proof-organization}

Section~\ref{framework} fixes the common physical and verification
conventions. Section~\ref{chaos} constructs genuine first returns,
realizes every symbolic itinerary, proves uniqueness and uniform
hyperbolicity, and converts return complexity to physical time.
Section~\ref{kam} isolates the periodic cores, straightens the
preserved section flux, certifies nonlinear twist, and suspends
invariant circles into physical vortex tubes.
Section~\ref{heteroclinic} identifies endpoint manifolds, reduces
their normal evolution to a scalar equation, and propagates cone and
polynomial bounds across the symmetric network.
Section~\ref{verification} describes the formal proof release.
The appendices supply exact validation domains, the entropy-comparison
proof, jet conventions, cubic normalization, connection lists,
analytic endpoint disks, and theorem-to-source concordances.

The main results of this paper are formally verified in Lean~4 with Mathlib. The Lean project, with build instructions and a table matching each result to its Lean declaration, is at \leanrepo. Validated enclosures and polynomial certificates are produced by external programs; Lean checks every bound they supply and its use in the analytic constructions.

\section{Common physical and verification framework}\label{framework}

\subsection{The fixed field, physical time, and the universal cover}

The field $u$ is real analytic and divergence free, and periodicity makes
its jointly real-analytic flow complete. We use the Euclidean metric on
$\mathbb R^3$ and the induced flat metric on $\mathbb T^3$. The lifted
flow commutes with the deck translations $X\mapsto X+2\pi k$,
$k\in\mathbb Z^3$. A periodic torus streamline can therefore have
nonzero lifted displacement. Winding and mean velocity always refer
to this universal-cover convention.

For periodic-core computations only space is rescaled:
$X=\pi\widetilde X$ and
$\widetilde u(\widetilde X)=u(\pi\widetilde X)/\pi$ on
$(\mathbb R/2\mathbb Z)^3$. Thus
\[
\widetilde\Phi_t(\widetilde X)=\pi^{-1}\Phi_t(\pi\widetilde X),
\]
with physical time unchanged. A scaled deck vector
$w\in2\mathbb Z^3$ represents the physical displacement $W=\pi w$.
The symbols $\Phi_t$ and $\varphi_t$ denote the same physical flow;
in the heteroclinic section $V$ denotes the same field as $u$.
Map symbols and scalar coefficients are local to their respective
sections: the induced horseshoe return $\rho$ in Section~\ref{chaos}
is distinct from the scalar flux density $\rho$ in Section~\ref{kam}.

\subsection{Returns, preserved flux, and suspension}

All geometric conclusions refer to actual flow events. For the horseshoe
we establish genuine first returns on the specified section pieces.
For the periodic cores the selected translated event map need not be
first return to the whole torus section; a local first-return germ near
the core is established before suspension. These distinctions prevent
counting a section iterate as an equal amount of physical time or
assuming an embedded flow tube from an arbitrary closing map.

Incompressibility preserves the flux form through a transverse section.
Variable return time means that ordinary area in a chosen chart need
not be preserved. Section~\ref{b-flux} derives the precise density
identity and Section~\ref{b-flux-coordinates} straightens that density
before computing nonlinear twist. The chaotic and regular conclusions
then require different suspension arguments: physical flight times
control entropy and streamline growth, while an analytic roof equation
gives time-preserving conjugacies on KAM tori.

\subsection{Exact data and finite certificates}

The analytic arguments specify which finite inequalities suffice for
the conclusions. Validated flight and variational enclosures provide
the return estimates; exact integer identities and rational comparisons
provide the polynomial barriers and quantitative arithmetic. Exact
binary64 input tokens denote binary rationals. Decimal output bounds
are rounded outward and compared rationally. In particular an exact
input rectangle is not reconstructed by treating its printed decimals
as decimal rationals or by rounding subsequent real additions.

The main text explains why those estimates imply statements about the
physical flow and its invariant manifolds. The appendices retain the
precise domains and conventions, including the distinction between
fixed-time derivatives and variable-time event derivatives. The
formal source concordances in Appendix~\ref{app-concordance} identify
the declarations supporting each theorem family.

\section{Uniformly hyperbolic chaos and quantitative complexity}\label{chaos}

The return graph has two excursions with different lengths and different
physical flight times. Covering relations produce every itinerary;
derivative cones supply uniqueness and hyperbolicity. Keeping these
two tasks separate is essential: symbolic realization alone would not
prove a Cantor conjugacy. The final steps count physical orbit segments,
periodic streamlines and lifted displacement, and construct an invariant
positive-entropy probability.

\subsection{The horseshoe and its quantitative consequences}\label{a-results}

Write \(u\) for the field at \(A=B=C=1\) and \(\varphi_t\) for its
complete, jointly real-analytic flow on \(\mathbb T^3\). We use natural
logarithms and measure flow entropy by the time-one map. The transverse
section is
\[
\Sigma^+=\{z=\pi\pmod {2\pi}:\sin y+\cos x>0\}.
\]

Our construction uses eight disjoint closed parallelograms in this
section,
\[
\mathcal N=\{N_0,M_{-3},M_{-2},M_{-1},M_0,M_1,M_2,M_3\}.
\]

Their nine transitions form the following graph \(G\); arrows denote one
return to \(\Sigma^+\), not equal amounts of physical time.

\begin{center}\setlength{\unitlength}{1pt}\begin{picture}(400,88)
\put(20,42){\makebox(0,0){$N_0$}}
\put(34,42){\vector(1,0){22}}
\put(70,42){\makebox(0,0){$M_{-3}$}}
\put(84,42){\vector(1,0){22}}
\put(120,42){\makebox(0,0){$M_{-2}$}}
\put(134,42){\vector(1,0){22}}
\put(170,42){\makebox(0,0){$M_{-1}$}}
\put(184,42){\vector(1,0){22}}
\put(220,42){\makebox(0,0){$M_0$}}
\put(234,42){\vector(1,0){22}}
\put(270,42){\makebox(0,0){$M_1$}}
\put(284,42){\vector(1,0){22}}
\put(320,42){\makebox(0,0){$M_2$}}
\put(334,42){\vector(1,0){22}}
\put(370,42){\makebox(0,0){$M_3$}}
\put(20,64){\makebox(0,0){$\circlearrowleft$}}
\put(20,80){\makebox(0,0){$a$}}
\put(370,34){\line(0,-1){20}}
\put(370,14){\line(-1,0){350}}
\put(20,14){\vector(0,1){20}}
\put(195,0){\makebox(0,0){$b$: eight section returns}}
\end{picture}\end{center}

The first loop \(a\) returns directly to \(N_0\). The second loop \(b\)
visits all seven \(M\) rectangles before returning to \(N_0\). Thus a
binary sequence specifies successive choices of a short or a long
excursion. Section~\ref{a-covering} describes the rectangles and the estimates that
make this schematic an actual return geometry for the ABC flow.

Two return systems will be useful. Let \(P\) be first return to
\(\Sigma^+\), and let \(S\) consist of points in \(\bigcup\mathcal N\)
whose complete two-sided \(P\)-orbits remain there and follow \(G\). Put
\(\Lambda=S\cap N_0\), and let \(\rho\) be the induced first return to
\(N_0\). The clocks and flow tubes are

\begin{description}
\tightlist
\item[Section system]
\((S,P)\)
\item[One iterate]
One edge of \(G\)
\item[Physical return time]
\(\tau_\Sigma\)
\item[Flow tube]
\(\widehat S=\{\varphi_s(x):x\in S,\ 0\le s\le\tau_\Sigma(x)\}\)
\end{description}

\smallskip

\begin{description}
\tightlist
\item[Section system]
\((\Lambda,\rho)\)
\item[One iterate]
One loop \(a\) or \(b\)
\item[Physical return time]
\(\tau_0\)
\item[Flow tube]
\(\Gamma=\{\varphi_s(x):x\in\Lambda,\ 0\le s\le\tau_0(x)\}\)
\end{description}

\smallskip

On the short branch \(\rho=P\) and \(\tau_0=\tau_\Sigma\); on the long
branch \(\rho=P^8\) and \(\tau_0\) is the sum of eight successive
section times. The following constants bound these different clocks:
\[
8.491755342\le\tau_\Sigma\le\tau^+:=23.520849252,
\qquad U_a=15.831648573,\quad U_b=127.395180598,
\]
where \(\tau_0\le U_a\) on branch \(a\) and \(\tau_0\le U_b\) on branch
\(b\). In particular, \(\tau^+\) bounds a single section flight, not a
long loop.

\begin{theoremAone}[the hyperbolic horseshoe] The set \(\Lambda\) is a
nonempty compact Cantor set. Its actual first-return map \(\rho\) is a
homeomorphism, its positive roof \(\tau_0\) is continuous, and reading
successive loops gives a homeomorphism
\[
g:\Lambda\longrightarrow\{a,b\}^{\mathbb Z},\qquad g\circ\rho=\sigma\circ g.
\]

Thus every bi-infinite binary itinerary has exactly one realization in
\(N_0\), and \(h_{\rm top}(\rho)=\log 2\). The tubes \(\Gamma\) and
\(\widehat S\) are nonempty, compact, and invariant under every real
flow time. On each tube \(u\) is nonzero and there is a continuous
invariant splitting
\[
T_x\mathbb T^3=E_x^s\oplus\mathbb R u(x)\oplus E_x^u,
\qquad \dim E_x^s=\dim E_x^u=1.
\]

There are uniform constants \(C_s,C_u>0\) such that, for every
\(t\ge0\),
\[
\|D\varphi_t(x)v\|\le C_s e^{-(\log2)t/\tau^+}\|v\|\quad(v\in E_x^s),
\qquad
\|D\varphi_{-t}(x)v\|\le C_u e^{-(\log3)t/\tau^+}\|v\|\quad(v\in E_x^u).
\]

The corresponding time-one entropies satisfy
\[
h_{\rm top}(\varphi_1|_\Gamma)>0.01313142,
\qquad h_{\rm top}(\varphi_1|_{\widehat S})>0.01313142.
\]

In particular
\(h_{\rm top}(\varphi_1\text{ on }\mathbb T^3)>0.01313142\). Here the
horseshoe assertion consists of the Cantor conjugacy and the uniformly
hyperbolic flow tubes; local maximality is not part of the statement. We
keep the two tubes distinct throughout the argument and do not need an
identification between them.
\end{theoremAone}

To count individual section returns, use the two-sided graph shift
\(\Sigma_G\). The compact set \(S\) and the homeomorphism \(P|_S\) have
a continuous onto itinerary map \(h:S\to\Sigma_G\) satisfying
\(h\circ P=\sigma\circ h\). The uniqueness argument in Section~\ref{a-hyperbolicity} makes
this map a conjugacy as well. If \(\mathsf A\) is the adjacency matrix
of \(G\), its Perron root \(\lambda_A\) satisfies the loop equation
\(\lambda_A^{-1}+\lambda_A^{-8}=1\): the two terms correspond to loops
of lengths one and eight. Equivalently, it is the positive root greater
than one of
\[
\lambda_A^8=\lambda_A^7+1,\qquad
\lambda_A\in[1.2320546314285716,1.2320546314285727],
\]
and \(\log\lambda_A\in[0.208683207820198,0.20868320782019895]\). In
particular \(h_{\rm top}(P|_S)\ge\log\lambda_A\).

\begin{theoremAtwo}[periodic streamlines and their drift] Let
\(N_P(n)\) count geometric periodic \(P\)-orbits in \(S\) with least
\(P\)-period at most the integer \(n\ge1\). Let \(N_\varphi(T)\) count
geometric periodic streamlines in \(\widehat S\) with least physical
period at most \(T\). Then
\[
N_P(n)\ge\frac{\lambda_A^{n-7}}n\quad(n\ge1),
\qquad
N_\varphi(T)\ge\frac{\tau^+\lambda_A^{-8}}T\lambda_A^{T/\tau^+}
\quad(T\ge\tau^+).
\]

Consequently their lower exponential growth rate in physical time is at
least \((\log\lambda_A)/\tau^+>0.00887226\). Every nonempty closed
admissible graph word is realized by a periodic streamline. If it
contains \(p\) short loops and \(q\) long loops, its lift has
displacement
\[
2\pi\bigl[p(-1,1,1)+q(-6,8,8)\bigr],\qquad p,q\ge0,\quad p+q>0.
\]

Its third component is positive, so the lift does not close in
\(\mathbb R^3\). The time-averaged rotation vector is this displacement
divided by the word's closing time. Distinct primitive cyclic
itineraries give distinct streamlines; shifting or repeating a word need
not do so. The two counting inequalities are lower bounds, not
asymptotic formulas.
\end{theoremAtwo}

\begin{theoremAthree}[an invariant probability with positive entropy]
Define
\[
M_+:=\frac{\lambda_A^7 U_a+U_b}{\lambda_A^7+8}.
\]

There is an ergodic \(P\)-invariant probability \(\mu\) on \(S\) whose
itinerary pushforward is the Parry measure of \(\Sigma_G\), with
\[
h_\mu(P)\ge\log\lambda_A,\qquad
0<M:=\int_S\tau_\Sigma\,d\mu\le M_+.
\]

Its normalized suspension \(\widehat\mu\) on \(\widehat S\) is invariant
under every real flow time and ergodic for the real flow. It satisfies
\[
h_{\widehat\mu}(\varphi_1|_{\widehat S})=\frac{h_\mu(P)}M
\ge\frac{\log\lambda_A}{M_+}>0.01313139.
\]

Here \(M_+\) is a mean of certified upper bounds; it is not asserted to
equal the actual mean \(M\). The exact numerical enclosures are
\[
M_+\le15.891927403387943,\qquad
\frac{\log\lambda_A}{M_+}
\in[0.013131396999790547,0.013131396999790702].
\]
\end{theoremAthree}

This measure gives an additional description of the dynamics, although
its certified entropy bound is slightly weaker than the direct
topological bound in Theorem A.1. Ergodicity refers to this probability
and the entire real action; it does not assert ergodicity of the
time-one map or of ambient volume. The positive-entropy result also
supplies no fast-dynamo conclusion: positive entropy is a necessary
condition in the bound of Klapper--Young~\cite{ref19}, not a sufficient condition for
magnetic growth.

\subsection{Rectangles, crossings, and covering estimates}\label{a-covering}

An affine chart on each rectangle distinguishes an exit coordinate \(s\)
from an entry coordinate \(t\):
\[
\chi_N(s,t)=c_N+s e_N+t n_N,\qquad (s,t)\in[-1,1]^2.
\]

These are two-dimensional h-sets in the sense of
Zgliczy\'nski--Gidea~\cite{ref15}, with the convention of
Wilczak--Zgliczy\'nski~\cite{ref14}.
The exit edges are \(s=\pm1\). A return map covers its target when its
image stays inside the target's entry strip and its exit edges pass
beyond the two opposite target edges. The picture below shows the
positive orientation; the negative orientation reverses left and right.

\begin{center}\small\ttfamily
\setlength{\unitlength}{0.525em}%
\begin{picture}(66,16)
\put(18,14.6){target entry strip: \textminus1 < t < 1}
\put(7,12.2){image of exit edge}
\put(31,12.2){target square}
\put(51,12.2){image of exit edge}
\put(14,9.8){s = \textminus1}
\put(58,9.8){s = +1}
\put(17,4){\line(0,1){5.2}}
\put(61,4){\line(0,1){5.2}}
\put(29,3.4){\framebox(18,7.2){}}
\put(16,0){< \textminus1}
\put(34,0){exit coordinate s}
\put(59,0){> +1}
\end{picture}
\end{center}

These are schematic inequalities, not a plot of numerically sampled
orbits. The exact centers and chart vectors, together with all per-edge
time bounds, are specified in the
\hyperref[app-chaos-data]{appendix on numerical validation}. The rectangles
inject into the torus and distinct rectangles have flat torus distance
at least \(\varepsilon_0=3.3003\cdot10^{-6}\).

For the planar calculation, choose representatives of the rectangles in
\(z=\pi\) on the universal cover. After a lifted flight reaches
\(z=3\pi\), translate it by an integer multiple of \(2\pi\) in each
coordinate to express it in the target chart. Thus a leg map is
\[
\widetilde P_e(x)=\widetilde\varphi_{\tau_e(x)}(x)-2\pi d_e,
\qquad d_e\in\mathbb Z^3,\quad(d_e)_z=1.
\]

The representatives need not lie in one fundamental domain. The
translating vector records the choice of target representative; for a
complete loop, its sum is the actual deck displacement. Derivatives are
unaffected by these constant translations.

The following estimates summarize what the numerical part must prove.
All are uniform on the domains indicated; the full event and corridor domains are specified in Appendix~\ref{app-chaos-data}.

\begin{description}
\tightlist
\item[Purpose]
Section transversality
\item[Certified estimate]
\(\dot z\ge1.0966\); on \(N_0\), \(\dot z\ge1.1023890\)
\item[Domain]
Entire closed rectangles
\end{description}

\smallskip

\begin{description}
\tightlist
\item[Purpose]
Analytic return event
\item[Certified estimate]
\(\dot z>1.09\)
\item[Domain]
Entire source square and its closed event window
\end{description}

\smallskip

\begin{description}
\tightlist
\item[Purpose]
Entry confinement
\item[Certified estimate]
Clearance at least \(0.5484010819029745\) from the entry-strip boundary
\item[Domain]
Entire closed source square
\end{description}

\smallskip

\begin{description}
\tightlist
\item[Purpose]
Exit crossing
\item[Certified estimate]
Oriented overshoot at least \(2.6790333939088202\)
\item[Domain]
Both closed exit faces
\end{description}

\smallskip

\begin{description}
\tightlist
\item[Purpose]
Hyperbolicity
\item[Certified estimate]
Secant cone inequality and slope bounds of Section~\ref{a-hyperbolicity}
\item[Domain]
Entire closed source square
\end{description}

\smallskip

\begin{description}
\tightlist
\item[Purpose]
Physical clocks
\item[Certified estimate]
\(8.491755342\le\tau_\Sigma\le23.520849252\); loop bounds \(U_a,U_b\)
\item[Domain]
All admissible flights and loops
\end{description}

\smallskip

The enclosures come from the flow and its variational equation. The
bounds \(\|Du\|\le\sqrt2\) and \(\|D^2u\|\le1\) control the remainder
terms. First return requires more than finding a transverse endpoint:
the whole flight must be kept away from earlier section crossings. Near
departure, the identity
\[
z''=\cos y\cos z-\sin x\sin z
\]
controls the initial height while retaining its dependence on source
coordinates. The subsequent trajectory remains in \(\pi<z<3\pi\) until
it enters a window where \(z\) is strictly increasing through \(3\pi\).
Section~\ref{a-realization} uses precisely this corridor and crossing information.

\subsection{From covering relations to symbolic orbits}\label{a-realization}

\subsubsection{Genuine first returns}\label{a-first-returns}

For each edge of \(G\), the corridor and transverse crossing of Section~\ref{a-covering} show that arrival at \(z=3\pi\) is the first positive section
crossing. The implicit-function theorem makes the event time and return
map analytic on an open section neighborhood of the closed source
rectangle; the strict corridor inequalities exclude earlier crossings
throughout that neighborhood. Thus the physical first return agrees with
the lifted leg map after projection to the torus. These local return
maps agree on overlaps and are injective. Indeed, if two first returns
coincide, flow uniqueness puts the starting points on one orbit; unequal
return times would place one starting point strictly between the other
and its first return. Hence both the starting points and return times
agree.

\subsubsection{A closed chain has a periodic realization}\label{a-periodic-chain}

In source and target charts write each leg as \(g_j=(g_j^s,g_j^t)\). The
estimates in Section~\ref{a-covering} give
\[
g_j^t([-1,1]^2)\subset(-1,1),\qquad
\sigma_jg_j^s(-1,t)<-1,\quad \sigma_jg_j^s(1,t)>1,
\quad \sigma_j\in\{-1,1\}.
\]

The first condition confines the whole image in its entry direction; the
second sends opposite exit edges beyond opposite target edges. These two
facts force a periodic point on every closed chain.

To find a periodic realization, choose one unknown point in each
rectangle of a chain of length k. In charts, its coordinates are
\((s_j,t_j)\) in \([-1,1]^{2k}\). With indices modulo k, define
\[
F_j=g_j^s(s_j,t_j)-s_{j+1},\qquad
G_j=g_j^t(s_j,t_j)-t_{j+1}.
\]

Assign \(F_j\) to coordinate \(s_j\) and \(G_j\) to coordinate \(t_{j+1}\). For
\(\sigma_j=1\), \(F_j\) is negative on \(s_j=-1\) and positive on \(s_j=1\); for \(\sigma_j=-1\)
these signs reverse. \(G_j\) is positive on \(t_{j+1}=-1\) and negative on
\(t_{j+1}=1\). Each coordinate has exactly one assigned function. Reverse
signs of components as needed and apply Poincar\'e--Miranda (Kulpa~\cite[p.~128]{ref16}). A common zero gives \(g_j(s_j,t_j)=(s_{j+1},t_{j+1})\) around
the whole chain. This proof includes k=1 and the two negatively oriented
legs \(M_{-1}\to M_0\) and \(M_1\to M_2\).

\subsubsection{From periodic chains to all itineraries}\label{a-all-itineraries}

Put \(X=\bigcup\mathcal N\). This is compact, and \(P\) is continuous on
\(X\). In the compact product \(X^{\mathbb Z}\), let \(\Omega\) consist
of sequences satisfying \(x_{j+1}=P(x_j)\) and one of the nine
prescribed source/target pairs at each \(j\). These are closed
conditions, so \(\Omega\) is compact. Evaluation at zero is injective:
forward iterates are determined by \(P\), and backward iterates by its
injectivity. Its image is \(S\), and compactness makes evaluation a
homeomorphism onto \(S\). Shifting the sequences makes \(P|_S\) a
homeomorphism. Reading the h-set labels is continuous since the eight
h-sets are separated compact sets.

Every finite admissible word extends to a closed word, since \(G\) is
strongly connected. The closed-chain argument gives a periodic sequence
for that closed word. For any bi-infinite admissible itinerary, apply
this to successively larger centred windows and take a compact limit in
\(\Omega\). This gives the itinerary factor onto \(\Sigma_G\). In
particular \(\Lambda=S\cap N_0\) is nonempty and compact. The two
first-return branches to \(N_0\) are relatively clopen in \(\Lambda\),
according as the next h-set is \(N_0\) or \(M_{-3}\). On them \(\rho\)
equals \(P\) or \(P^8\), and its roof \(\tau_0\) is the sum of one or eight
continuous section roofs. Hence both \(\rho\) and its positive roof are
continuous. The backward itinerary provides the inverse; compactness
makes \(\rho\) a homeomorphism. All intermediate section crossings on
the long branch lie in the seven disjoint \(M\) h-sets, so this is the
flow's first return to \(N_0\). Reading loops starting at each \(N_0\)
visit gives a continuous factor \(g\) with \(g\circ\rho=\sigma\circ g\);
the same periodic-window argument makes it onto.

\subsection{Uniqueness and uniform hyperbolicity}\label{a-hyperbolicity}

\subsubsection{Two roles for the derivative estimates}\label{a-cone-roles}

A covering argument ensures existence, but it does not by itself prevent
two points from having the same itinerary. The derivative enclosures
serve two purposes: a secant inequality separates points with the same
itinerary, and contraction of slopes constructs the invariant tangent
directions. Both estimates hold on entire closed source squares, so they
apply to every orbit realized by the covering argument.

At a transverse event, a tangent column U becomes \(U-u\,U_z/u_z\); the
positive crossing speed bounds the denominator. Applying the inverse
destination chart gives the return derivative. Constant deck
translations do not change derivatives.

Let \(Q(v)=v_1^2-v_2^2\) and \(|v|^2=v_1^2+v_2^2\). The whole-square
derivative hulls imply, for every leg g and every pair x,y in its
square,
\[
Q(g(x)-g(y))-Q(x-y)\ge\tfrac1{10}|x-y|^2.
\]

To obtain invariant directions, write the return derivative in chart
coordinates as \(D=\begin{pmatrix}a&b\\c&d\end{pmatrix}\). Seven legs
satisfy
\[
|a|-|b|\ge3,\qquad |a|-|c|\ge3,\qquad
|c|+|d|\le\tfrac12,\qquad |\det D|\le6.
\]

For \(M_{-2}\to M_{-1}\) and \(M_2\to M_3\), the smaller vertical row
gives the alternative sufficient bounds
\[
|a|-|b|\ge2,\quad |a|-|c|\ge3,\quad
|c|+|d|\le\tfrac13,\quad |\det D|\le\tfrac83,\quad
|a|-\tfrac16|b|\ge3.
\]

The forward slope transform is \(s\mapsto(c+ds)/(a+bs)\); its difference
at s,t is \(\det(D)(s-t)/((a+bs)(a+bt))\). The displayed bounds
therefore make it a 2/3 contraction of {[}-1,1{]} into {[}-1/6,1/6{]};
the backward stable-slope transform is a 2/3 contraction of {[}-1,1{]}
into itself. The resulting unstable multiplier has absolute value at
least 3 and the stable multiplier at most 1/2. Nonzero stable
multipliers follow from the return map's inverse.

\subsubsection{A complete itinerary determines one point}\label{a-unique-itinerary}

Suppose two points follow the same complete graph itinerary, and write
\(v_j\) for their difference in the chart of the \(j\)th rectangle. The
secant inequality gives
\[
Q(v_{j+1})\ge Q(v_j)+\tfrac1{10}|v_j|^2.
\]

If \(Q(v_j)>0\) at one index, then \(|v_j|^2\ge Q(v_j)\) makes it grow
geometrically forward. If \(Q(v_j)<0\), the same inequality makes its
magnitude grow geometrically backward. Both alternatives contradict the
boundedness of two orbits in the chart squares. Thus \(Q(v_j)=0\) for
every \(j\), and the inequality then forces \(v_j=0\).

The onto graph coding from Section~\ref{a-realization} is therefore injective. Compactness
makes it a homeomorphism. The same conclusion holds for the binary loop
coding: a sequence of loops specifies a complete graph itinerary
starting at \(N_0\). This proves the Cantor conjugacy in Theorem A.1.

The slope transforms have a different purpose. Iterating their
contractions along the past and future of each itinerary constructs
continuous invariant unstable and stable section lines. In chart
coordinates choose the spanning vectors \((1,s_u(x))\) and
\((s_s(x),1)\), with \(|s_u|\le1/6\) and \(|s_s|\le1\). The lines are
transverse because \(|s_us_s|<1\). Their signed return multipliers,
denoted by \(\alpha_u\) and \(\alpha_s\), satisfy
\[
|\alpha_u|\ge3,\qquad 0<|\alpha_s|\le\tfrac12.
\]

These are the expansion and contraction per section return. To obtain
hyperbolicity for the flow, one must also account for the variation of
the return time.

\subsubsection{Correcting section directions in the flow direction}\label{a-flow-splitting}

Let \(v(x)\) be either of the section vectors just constructed,
expressed as an actual tangent vector through its affine chart, so that
\(DP(x)v(x)=\alpha(x)v(Px)\). Differentiating
\(P(x)=\varphi_{\tau_\Sigma(x)}(x)\) gives
\[
D\varphi_{\tau_\Sigma(x)}(x)v(x)
=DP(x)v(x)-d\tau_\Sigma(x)[v(x)]\,u(Px).
\]

The last term explains why a section line cannot simply be transported
through one flight and identified with the same line at the next
section. Write \(b(x)=d\tau_\Sigma(x)[v(x)]\) and look instead for a
corrected vector \(w(x)=v(x)+c(x)u(x)\). Since the flow transports its
generating field,
\[
D\varphi_{\tau_\Sigma(x)}(x)w(x)
=\alpha(x)v(Px)+(c(x)-b(x))u(Px).
\]

This equals \(\alpha(x)w(Px)\) exactly when

\[
c(x)=b(x)+\alpha(x)c(Px).                                      \tag{1}
\]

For the stable direction, the right side of (1) is a contraction on the
bounded continuous functions, with contraction factor at most \(1/2\).
It therefore has a unique continuous solution. For the unstable
direction, rewrite the equation at \(P^{-1}y\) as
\[
c(y)=\frac{c(P^{-1}y)-b(P^{-1}y)}{\alpha(P^{-1}y)}.
\]

This is a contraction with factor at most \(1/3\). Thus both section
lines have bounded continuous flow-direction corrections. Their
corrected lines and \(\mathbb Ru(x)\) remain independent: projection
along \(u\) onto the section recovers the two transverse section lines.

Transport these corrected lines through each flight. Equation (1) makes
the definitions agree at return seams and yields invariance under every
real flow time. The vector field is nonzero on the sections by
transversality, and hence nonzero throughout each flight by uniqueness
of solutions. The finite collection of charts, compactness, and bounded
flight times give uniform bounds on chart changes, corrections, and
partial-flight derivatives. A flight interval of length \(t\) contains
at least \(t/\tau^+-2\) complete section flights. Multiplying the return
factors and absorbing the two end pieces into constants gives the rates
\((\log2)/\tau^+\) and \((\log3)/\tau^+\) in Theorem A.1. This
construction applies on the full-section tube \(\widehat S\) and on
\(\Gamma\).

\subsection{From symbolic complexity to physical time}\label{a-time}

\subsubsection{The entropy cost of a long excursion}\label{a-entropy-cost}

A binary choice contributes information, but a long excursion consumes
more time. We therefore count words under a physical-time budget. For
\(x\in\Lambda\), let \(T_j(x)=\sum_{i=0}^{j-1}\tau_0(\rho^i x)\) be its
\(j\)th return time to \(N_0\), with \(T_0(x)=0\). There are constants
\(\varepsilon,\delta>0\), independent of word length and observation
time, such that if \(x,y\in\Lambda\) and
\(\operatorname{dist}(\varphi_k x,\varphi_k y)<\delta\) for every
integer \(0\le k<N\), then \(g(x)_j=g(y)_j\) whenever
\(T_j(x)+\varepsilon<N\).

Here is the timing argument. Compactness and positivity give a uniform
gap \(r>0\) between returns. For every \(\eta>0\), the compact middle
portions \(\eta\le t\le\tau_0(x)-\eta\) of all return arcs are disjoint
from \(N_0\), hence uniformly separated from it. Two close orbit
segments therefore have return clocks matching within \(\eta\) in both
directions. With \(2\eta<r\), an extra or skipped return would require a
return strictly between two consecutive returns of the other orbit; both
clocks start at zero, so their indices match. Choose \(\eta\) also small
relative to the separation of the two compact symbol cylinders. The
bounded flow speed then makes matched returns carry the same symbol.
Uniform continuity of \(\varphi_t\) for \(0\le t\le1\) converts
closeness at integer times into closeness throughout the intervening
intervals. Keeping the fixed end margin \(\varepsilon\) gives the stated
assertion.

Let \(W\) be a nonempty family of equal-length binary words whose roof
cost is at most the positive integer \(B\). Concatenating \(n\) blocks
gives \(\lvert W\rvert^n\) distinct words of cost at most \(nB\); onto
coding supplies one realizing point for each. For integer
\(N>nB+\varepsilon\), the timing assertion makes these points
\(\delta\)-separated under the time-one map before time \(N\). Take
\(N=nB+C\) with fixed integer \(C>\varepsilon\) and pass to exponential
growth rates. This gives
\(h_{\rm top}(\varphi_1)\ge\log\lvert W\rvert/B\). The realizing points
lie in \(\Lambda\), which is contained in \(S\); the same separated sets therefore
prove the bound for \(\varphi_1|_{\widehat S}\).

If the proportion of long symbols is \(p\), the exponential number of
words per symbol is approximately \(\exp(H(p))\), where
\(H(p)=-p\log p-(1-p)\log(1-p)\). Their time cost per symbol is at most
\((1-p)U_a+pU_b\). This suggests maximizing information per unit time,
\(H(p)/((1-p)U_a+pU_b)\). We need only one rational choice that gives
the stated bound: \(p=3/16\).

For an explicit finite word family, take \(m=100000000\), words of
length \(16m\) containing exactly \(3m\) long symbols, and
\(B=58799697325\). Their common cost is
\(3mU_b+13mU_a=58799697324.3\le B\) and their number is
\(\binom{16m}{3m}\). The summands \(\binom{16m}{k}3^k13^{16m-k}\)
increase up to \(k=3m\) and decrease afterwards, by their adjacent-term
ratio. The binomial expansion gives
\[
\log|W|\ge16m\log16-3m\log3-13m\log13-\log(16m+1).
\]

The rational log bounds in Appendix~\ref{app-chaos-data} certify that the right side is
strictly greater than \(0.01313142B\). Thus the bound holds on both \(\Gamma\)
and \(\widehat S\), since the realizing points lie in \(\Lambda\).

\subsubsection{Periodic words, section orbits, and streamlines}\label{a-periodic-count}

Counting based words overcounts geometric orbits. The required
correction is only polynomial, so the exponential growth survives. Let
\(w_n\) count length-\(n\) closed graph paths based at \(N_0\). The two
first-return loops have lengths 1 and 8, so \(w_0=\cdots=w_7=1\) and
\(w_n=w_{n-1}+w_{n-8}\) for \(n\ge8\). Since
\(\lambda_A^8=\lambda_A^7+1\), induction gives
\(w_n\ge\lambda_A^{n-7}\). The closed-chain argument of Section~\ref{a-realization}
supplies a point fixed by \(P^n\) for each such path. Distinct based
paths cannot share a point, because the h-sets are disjoint. One
geometric periodic orbit supplies at most \(n\) such points, so
\(N_P(n)\ge w_n/n\). A periodic \(P\)-orbit of length \(m\le n\) gives
one streamline with period at most \(m\tau^+\); conversely, first-return
section intersections along a streamline form one \(P\)-orbit. Taking
\(n=\lfloor T/\tau^+\rfloor\), and using \(n\ge T/\tau^+-1\) and
\(1/n\ge\tau^+/T\), proves the flow bound. A primitive cyclic itinerary
cannot have a lift with smaller \(P\)-period, and inequivalent cyclic
itineraries cannot belong to the same streamline. The first-return
property also shows that the flight-time sum of a primitive cyclic
itinerary is its least physical period.

\subsubsection{Lattice displacement}\label{a-displacement}

Summing the translating vectors around the short and long loops gives
\(d_a=(-1,1,1)\) and \(d_b=(-6,8,8)\). A closed word with \(p\) short
and \(q\) long loops therefore has displacement \(2\pi(pd_a+qd_b)\) on
the universal cover. Its third component is \(2\pi(p+8q)>0\). Repeating
the word adds this same displacement at each period, so its lift drifts
ballistically. Dividing by the word's closing time gives the rotation
vector in Theorem A.2. This also explains why counting closed torus
streamlines does not count closed curves on the universal cover.

\subsection{An invariant probability and suspension entropy}\label{a-measure}

The direct argument above counts orbit segments. A second construction
produces a probability measure witnessing positive entropy. It uses the
full-section system \((S,P)\) of Section~\ref{a-results} and its roof \(\tau_\Sigma\).
This roof is continuous: event times are analytic on each of the
finitely many separated pieces. It is bounded below by 8.491755342 and
above on each edge cylinder by that edge's common certified flight-time
endpoint.

The graph G is primitive. Every vertex reaches \(N_0\) and then every other
vertex in at most fourteen steps; self-loops at \(N_0\) extend these paths to
exactly fourteen steps. For its adjacency matrix \(\mathfrak A\), choose positive left
and right Perron vectors with
\[
\mathsf A r=\lambda_A r,\qquad \ell^T\mathsf A=\lambda_A\ell^T,
\qquad \sum_i\ell_i r_i=1.
\]

The two-sided Parry measure \(\nu\) assigns the cylinder \([i_0,\allowbreak \ldots,\allowbreak i_n]\)
mass
\[
\nu([i_0,\ldots,i_n])
=\ell_{i_0}r_{i_n}\lambda_A^{-n}\prod_{k=0}^{n-1}\mathsf A_{i_k,i_{k+1}}.
\]

It is ergodic and has metric entropy \(\log\lambda_A\) (Parry--Pollicott~\cite[Theorem
2.2, Proposition 2.3 and Theorem 3.5]{ref17}).

\subsubsection{Transporting the Parry measure to the section}\label{a-transporting-the-parry-measure-to-the-section}

Section~\ref{a-hyperbolicity} proves that \(h:S\to\Sigma_G\) is a conjugacy. We can
therefore transport \(\nu\) directly:
\[
\mu=(h^{-1})_*\nu.
\]

This probability is \(P\)-invariant and ergodic. Pulling back symbolic
partitions gives \(h_\mu(P)\ge\log\lambda_A\). The Parry weights also
control the physical clock: the short edge has probability
\(\lambda_A^7/(\lambda_A^7+8)\) and each of the eight long-loop edges
has probability \(1/(\lambda_A^7+8)\). Consequently
\[
0<M=\int\tau_\Sigma\,d\mu
\le\frac{\lambda_A^7U_a+U_b}{\lambda_A^7+8}=M_+.
\]

The eight long-loop flights contribute their sum \(U_b\) to this mean.

\subsubsection{Suspending to the physical flow}\label{a-suspending-to-the-physical-flow}

The closed strip \(\{(x,s):x\in S,\ 0\le s\le\tau_\Sigma(x)\}\), with
\((x,\tau_\Sigma(x))\) identified with \((Px,0)\), is homeomorphic to \(\widehat S\)
by \(J(x,s)=\varphi_s(x)\). First return makes these exactly the
identifications, and compactness gives the homeomorphism. The half-open
strip \(0\le s<\tau_\Sigma(x)\) gives unique measurable coordinates and
a jointly measurable real action. Its inverse need not be continuous at
return seams. Define
\[
\widehat\mu=J_*\!\left[\frac1M(\mu\times\mathrm{Leb})
\big|_{\{(x,s):0\le s<\tau_\Sigma(x)\}}\right].
\]

This is a probability invariant under every real flow time. For every
continuous f its occupation formula is
\[
\int f\,d\widehat\mu=\frac1M\int_S\int_0^{\tau_\Sigma(x)}
f(\varphi_s(x))\,ds\,d\mu(x).
\]

It is ergodic for the entire real action. An invariant set modulo null
sets for every real time has an exactly invariant representative,
obtained by Fubini and translation invariance of Lebesgue measure; its
section trace is P-invariant and hence null or conull.

Abramov's formula~\cite{ref18} gives
\[
h_{\widehat\mu}(\varphi_1|_{\widehat S})=\frac{h_\mu(P)}M.
\]

In Abramov's normalization the section measure is \(\mu/M\), so its roof
integral is one and its normalized base is \(\mu\). Concentration on the
closed tube identifies its metric entropy with that of the
inclusion-pushforward probability on \(\mathrm T^3\): finite observables extend off
the tube by a fixed label, preserving all name distributions.

The entropy-comparison lemma below gives
\(h_{\widehat\mu}(\varphi_1|_{\widehat S})\le h_{\rm top}(\varphi_1|_{\widehat S})\).
Hence
\[
h_{\rm top}(\varphi_1|_{\widehat S})
\ge h_{\widehat\mu}(\varphi_1|_{\widehat S})
\ge\frac{\log\lambda_A}{M_+}>0.01313139.
\]

This proves Theorem A.3. The direct block argument in Section~\ref{a-time} gives the
stronger topological lower bound 0.01313142.

\subsubsection{Entropy comparison}\label{a-entropy-comparison}

For a continuous map \(T\) of a compact metric space and a
\(T\)-invariant Borel probability \(\eta\), one has
\(h_\eta(T)\le h_{\rm top}(T)\); this is the easy half of the variational
principle (Goodwyn~\cite{ref33}; Walters~\cite[Theorem~8.6]{ref34}).
Here is the mechanism of the
inequality. Fix a finite measurable partition and replace its atoms by
compact subsets, leaving a set of arbitrarily small measure. Distinct
compact subsets are separated by a positive distance. A sufficiently
small Bowen ball can therefore predict each partition label, except at
times when the orbit visits the omitted set. Invariance bounds the error
probability uniformly in time. The entropy chain rule bounds the entropy
of an \(n\)-name by the logarithm of the number of Bowen balls needed to
cover the space, plus \(n\) times an error tending to zero. Divide by
\(n\) and take suprema over partitions. The
proof in Appendix~\ref{app-entropy} gives the full argument,
including measurable partitions and infinite entropy. It requires
neither invertibility nor ergodicity, so time-one ergodicity is
unnecessary for the present application.

\section{Certified periodic cores and stable KAM vortex tubes}\label{kam}

The regular-motion conclusion requires more than isolated periodic orbits
and unit-modulus Floquet multipliers. The decisive nonlinear quantity
is twist in coordinates adapted to the preserved section flux. After
certifying that quantity for the same cores as the period and spectral
data, we establish invariant-circle families and their positive measure.
Suspension then supplies embedded tori, orbital stability, physical-time
conjugacies and ballistic mean velocities.

\subsection{The physical vortex-tube theorem}\label{b-results}

Each component of $u$ is independent of its own coordinate, so
$\operatorname{div}u=0$. A closed streamline can nevertheless travel
through the universal cover: after one period its lift returns to its
starting point plus a lattice vector $W$. Nearby trajectories are
ballistic if their lifted displacement divided by elapsed time tends
to a nonzero vector.

A surrounding invariant two-torus acts as a barrier to transverse
motion. An accumulating family of these barriers gives stability of
the core; a positive-volume family describes a positive-volume set
of nearby trajectories. The two cores have displacements
$2\pi(1,0,0)$ and $2\pi(-1,-1,1)$, with minimal periods respectively
in $[3.23527732097,3.23527732099]$ and
$[12.38586462630,12.38586462637]$.
Section~\ref{b-data} identifies them uniquely by exact return-map problems.
Core~i is the periodic orbit of Xin--Yu--Zlato\v{s}~\cite{ref5}, which
Graham~\cite{ref8} also certified up to a flow symmetry;
\S\,\ref{prior-work} compares these works with Theorem B.

\begin{theoremBone}[KAM vortex tubes] For each of the two elliptic
cores in Theorem B.3, every sufficiently small neighborhood of the
periodic orbit contains a Cantor family of pairwise disjoint,
flow-invariant, embedded real-analytic two-tori. Each torus bounds a
solid-torus neighborhood of the core, and the union of the tori has
positive three-dimensional Lebesgue measure. On each torus the physical
flow is analytically conjugate, preserving time, to a linear flow with
Diophantine frequency ratio. The core is orbitally Lyapunov stable.

For every trajectory on one of these tori, a lift X(t) satisfies
\[
\lim_{t\to\infty}\frac{X(t)-X(0)}{t}=\frac{W}{\bar\tau},
\]
where \(\bar\tau\) is the mean physical return time on its section circle. For all
sufficiently small members of the families, these velocity vectors lie
in
\[
\begin{array}{lll}
\text{core i:}&s(1,0,0),&1.92797\leq s\leq1.95596,\\
\text{core ii:}&s(-1,-1,1),&0.50705\leq s\leq0.50752.
\end{array}
\]
\end{theoremBone}

Here \(s\) is the coefficient of the displayed winding vector. As the tori
shrink to the core, \(\bar\tau\) tends to the minimal period \(T\) by
continuity of the return time, so \(s\) tends to \(2\pi/T\), about
1.94208554 for core i and 0.50728677 for core ii; the displayed windows
are the bounds proved in \S\,\ref{b-ballistic}. The theorem
asserts no positive numerical tube radius or numerical lower bound for
the volume of the union.

Linear ellipticity is only the beginning of the argument. It describes
the first-order return as a rotation, but does not supply enclosing
invariant curves. The additional ingredient is \emph{twist}: the first
nonzero change in rotation angle with distance from the fixed point. A
return map of this three-dimensional incompressible flow preserves a
section flux density, which is generally nonconstant. We first convert
that flux to ordinary area, then certify that the cubic twist is
nonzero. The invariant-circle theorem applies in these coordinates.
Suspending its circles gives the physical tori, and a separate
return-time argument gives the stated conjugacies and velocities.

\subsection{Exact periodic-orbit and return-map data}\label{b-data}

Only space is rescaled in the computation. Write \(X=\pi\widetilde X\) and \(\widetilde u(\widetilde X)=u(\pi\widetilde X)/\pi\)
on \((\mathrm R/2\mathrm Z)^3\). If \(\Phi\) is the lifted physical flow, then
\[
\widetilde\Phi_t(\widetilde X)=\pi^{-1}\Phi_t(\pi\widetilde X).
\]

Thus all times below are physical times. A scaled deck vector \(w\in2\mathrm Z^3\)
corresponds to the physical displacement \(W=\pi w\). Decimal bounds in the
result tables are rounded outward and checked by rational comparisons.
The binary64 convention for input domains is specified separately below.

\begin{theoremBtwo}[hyperbolic orbit] There is a nonstationary periodic
orbit on \(\mathrm T^3\) with deck displacement \(2\pi(-1,1,1)\), minimal period in
{[}15.82797345328,15.82797345334{]}, and nontrivial Floquet multipliers
in {[}9.4269574,9.4269582{]} and {[}0.1060784,0.1060792{]}. It meets the
reversible shooting line at
\[
\widetilde X(a)=\left(\frac14,a,\frac12-a\right).
\]

The shooting zero is unique in the interval
\[
I=\left[\frac{8046839657889803}{2^{54}},
         \frac{8050442537591700}{2^{54}}\right].
\]

Its endpoints are approximately 0.446689333182804 and 0.446889333182804.
Uniqueness is restricted to this shooting problem and interval.
\end{theoremBtwo}

Numerically, the orbit of Theorem B.2 coincides with the orbit of the
horseshoe of Theorem A.1 that has itinerary \(a^\infty\): it crosses
\(\Sigma^+\) once per period, inside \(N_0\) at chart coordinates
\((s,t)\approx(0.0788,-0.3333)\); its period lies in the
\(N_0\to N_0\) flight bracket \([15.8258115,15.831648573]\); and its
displacement \(2\pi(-1,1,1)\) is \(2\pi d_a\) (\S\,\ref{a-displacement}).
The covering data of Appendix~\ref{app-chaos-data} record this crossing
in an interval-arithmetic claim marked as context only. Neither Theorem A
nor Theorem B uses the identification.

\begin{theoremBthree}[elliptic cores] The two return-map problems
specified below each have exactly one fixed point in the exact rectangle
\(B=m_0+[-r,r]^2\) defined by the following binary64 data:

\begin{description}
\tightlist
\item[Core]
i
\item[\(m_0\), first coordinate]
\textminus8.6976631967038602e\textminus18
\item[\(m_0\), second coordinate]
0.3913789686078778
\item[r]
1e\textminus2
\end{description}

\smallskip

\begin{description}
\tightlist
\item[Core]
ii
\item[\(m_0\), first coordinate]
\textminus0.58805936556394733
\item[\(m_0\), second coordinate]
0.62612326366878301
\item[r]
1e\textminus7
\end{description}

\smallskip

Each displayed token in this domain table denotes its correctly rounded
binary64 value; addition and subtraction defining B are exact real
operations, without rounding their sums or differences. Uniqueness is
asserted on this exact rectangle B. The resulting nonstationary periodic
orbits have the following minimal-period and transverse-return data.

\begin{description}
\tightlist
\item[Core]
i
\item[Deck displacement W]
\(2\pi(1,0,0)\)
\item[Minimal period]
{[}3.23527732097,3.23527732099{]}
\item[Return trace]
{[}\textminus1.964531550,\textminus1.964531549{]}
\item[Unoriented rotation number]
{[}0.4699817646,0.4699817647{]}
\end{description}

\smallskip

\begin{description}
\tightlist
\item[Core]
ii
\item[Deck displacement W]
\(2\pi(-1,-1,1)\)
\item[Minimal period]
{[}12.38586462630,12.38586462637{]}
\item[Return trace]
{[}1.1206969,1.1207011{]}
\item[Unoriented rotation number]
{[}0.1553327,0.1553342{]}
\end{description}

\smallskip

At each fixed point the return determinant is exactly one, and the two
nontrivial multipliers form a nonreal conjugate pair on the unit circle.
The determinant identity follows from preserved section flux (\S\,\ref{b-twist}). These
are the two cores of Theorem B.1.
\end{theoremBthree}

To specify the return problems, let p(a,b) embed an affine section in
the scaled cover, let \(e_1\) and \(e_2\) be its coordinate tangent vectors, and
let n be the indicated normal. The integer vector w selects a translated
target section. The data are:

\begin{description}
\tightlist
\item[Core]
i
\item[p(a,b) on source section]
\((-1/2,a,b)\)
\item[w]
(2,0,0)
\item[\(e_1,e_2\)]
(0,1,0),(0,0,1)
\item[Normal n]
(1,0,0)
\item[\(\kappa\) with \(e_1\times e_2=\kappa n\)]
1
\end{description}

\smallskip

\begin{description}
\tightlist
\item[Core]
ii
\item[p(a,b) on source section]
\((c+a+b,-a,b)\)
\item[w]
(\textminus2,\textminus2,2)
\item[\(e_1,e_2\)]
(1,\textminus1,0),(1,0,1)
\item[Normal n]
(1,1,\textminus1)
\item[\(\kappa\) with \(e_1\times e_2=\kappa n\)]
\textminus1
\end{description}

\smallskip

Here c=1793108191637563/1125899906842624 is the exact binary64 datum
displayed as 1.5926, rather than the rational 15926/10000. The target
section is the source translated by w. Let Q map a point of the source
section to its target crossing. The return in section coordinates is
\(P(a,b)=p^{-1}(Q(p(a,b))-w)\). Its fixed point is denoted m. The target
crossing is transverse on the certified domains.

For core i, the target-crossing branch is the unique crossing in
\([3.21527732098,\allowbreak 3.25527732098]\); for core ii its window is
\([12.38576462633,\allowbreak 12.38596462633]\). Each window specifies the lifted
target branch; the much narrower period enclosure in the table applies
to its fixed point.

For core ii the lifted functional \(n\cdot\widetilde X\) decreases by six. The intermediate
levels \(c-2\) and \(c-4\) already project to the same whole torus section. Thus
this Q does not establish first return to that whole section. For
suspension we restrict to a small disc around the core point, whose
first return is the selected branch; \S\,\ref{b-embedded-tori} proves this local property.

\subsection{Certifying the periodic cores}\label{b-isolation}

A periodic-orbit computation must establish both a closing trajectory
and its uniqueness on the claimed domain. We separate these tasks.
Existence comes from certified sign changes, using symmetry where
available. Uniqueness comes from a derivative bound for the closing
equation. Transversality then identifies the closing trajectory with a
fixed point of the chosen return map. Finally, its primitive winding
shows that the closing time is the minimal period.

\subsubsection{An injective closing equation}\label{b-closing}

For either elliptic core introduce a time variable s by \(T=\pi s\) and set
\[
G(a,b,s)=\pi^{-1}\bigl[\Phi_{\pi s}(\pi p(a,b))-\pi p(a,b)-W\bigr].
\]

This auxiliary time variable is useful for the derivative calculation;
the orbit periods and return times remain T. The derivative columns of G
are
\[
D\Phi_Te_1-e_1,\qquad D\Phi_Te_2-e_2,\qquad
u(\Phi_T(\pi p(a,b))).
\]

The key uniqueness test has a simple interpretation. Choose a fixed
rational matrix C approximating an inverse derivative. On a convex
domain, if
\[
\|I-CDG\|_\infty\leq q<1,
\]
then the difference between \(x\mapsto x-CG(x)\) at two points has norm at most q
times their distance. If both points were zeros of G, that difference
would equal their distance, forcing the points to coincide. The test
proves uniqueness without assuming that the two-variable return map has
already been differentiated.

For core ii, validated position and tangent enclosures give q=1/4
throughout the exact source rectangle B and the common time window of
\S\,\ref{b-data}. For existence, transversality defines a continuous two-variable
closing map on a smaller rectangle inside B. An invertible linear
combination of its components has opposite signs on each pair of
opposite faces. Poincar\'e--Miranda gives a zero. The transverse target
event identifies this zero with a fixed point of P, and the injectivity
test proves uniqueness on the entire stated rectangle.

For core i, position enclosures first force every possible closing zero
into the subrectangle with normalized source coordinates in
\([-3/5,3/5]^2\). On this smaller convex domain the same test gives
q=3/4. Existence uses reversibility, as in
Xin--Yu--Zlato\v{s}~\cite[\S2]{ref5}: closure reduces to a one-variable
quarter-flight condition, and certified opposite endpoint signs give a
zero by the intermediate value theorem. The unique target-crossing
branch identifies that zero with the unique fixed point on the full
rectangle B.

\subsubsection{Reversibility and the hyperbolic orbit}\label{b-reversibility}

For Theorem B.2 the affine reversor is
\[
\widetilde R(\widetilde X)=(1/2-\widetilde x,
1/2-\widetilde z,1/2-\widetilde y).
\]

Let L be its linear part. Direct trigonometry gives \(\widetilde u(\widetilde R\widetilde X)=-L\widetilde u(\widetilde X)\), so
uniqueness of solutions yields
\(\widetilde R\widetilde\Phi_t=\widetilde\Phi_{-t}\widetilde R\).
Translation by \(w=(-2,2,2)\) gives a second involution \(\widetilde R_b=T_w\widetilde R\). A
trajectory from \(\mathrm{Fix}(\widetilde R)\) to \(\mathrm{Fix}(\widetilde R_b)\) therefore closes after twice its
flight time: if \(q=\widetilde\Phi_\tau(p)\), then
\[
\widetilde\Phi_{2\tau}(p)
=\widetilde\Phi_\tau(\widetilde R_bq)
=\widetilde R_b\widetilde\Phi_{-\tau}(q)
=\widetilde R_bp=p+w.
\]

The shooting line in Theorem B.2 lies in \(\mathrm{Fix}(\widetilde R)\). Validated shooting bounds
isolate its intersection with \(\mathrm{Fix}(\widetilde R_b)\); the event is unique throughout
the common time window. Strict monotonicity of the resulting scalar
shooting function proves uniqueness on I.

The same symmetry recovers the full variational return from a
half-flight. If H is the half-flight derivative, differentiation of the
reversor identity gives the monodromy matrix \(M=LH^{-1}LH\). Liouville's
identity gives det M=1, and the nonzero velocity is a fixed vector of M.
Two transported columns enclose \(\mathrm{tr}\,M-1\). Factoring out the velocity
eigenvalue gives the two nontrivial Floquet multipliers in Theorem B.2,
one above and one below one, and hence hyperbolicity.

\subsubsection{Ellipticity and minimal periods}\label{b-ellipticity}

For each elliptic core, the flux identity proved next gives det DP(m)=1.
Its certified trace lies strictly between \(-2\) and 2, so the
characteristic polynomial has a nonreal conjugate pair of unit-modulus
roots. This gives the linear ellipticity and rotation intervals in
Theorem B.3.

All three orbits are nonstationary by transverse crossing. A
nonstationary periodic orbit has a least positive period. If the
certified closing time were k times that period, its winding would be k
times an integer vector. Each of our three winding vectors is primitive,
so k=1. This proves that the reported closing-time bounds are
minimal-period bounds.

\subsection{From conserved flux to nonlinear twist}\label{b-twist}

\subsubsection{The area form preserved by the return map}\label{b-flux}

The return time varies with the initial point. Consequently, volume
preservation of the flow does not by itself say that P preserves
ordinary area in the section coordinates. The correct area form measures
flux through the section.

Write \(\widetilde\Omega=d\widetilde X_1\wedge d\widetilde X_2\wedge d\widetilde X_3\) and \(\omega=\iota_{\widetilde u}\widetilde\Omega\). Divergence-free flow preserves \(\omega\). For
the event map \(Q(q)=\widetilde\Phi_{\tau(q)}(q)\), differentiation
gives
\[
DQ_q(v)=D\widetilde\Phi_{\tau(q)}(q)v+
\widetilde u(Q(q))\,d\tau_q(v).
\]

Every term involving the second summand vanishes when \(\omega\) is evaluated on
two such tangent vectors, since \(\omega\) already contracts one argument against
the velocity. The remaining term is preserved by the fixed-time
variational flow. In the affine section chart this identity becomes
\[
\rho(a,b)=\widetilde u(p(a,b))\cdot(e_1\times e_2)
=\kappa n\cdot\widetilde u(p(a,b)),\qquad
\rho(Pq)\det DP(q)=\rho(q).
\]

Periodicity identifies the source and translated target densities. At a
transverse fixed point, cancellation of \(\rho(m)\) gives det DP(m)=1.

The density is positive near both cores. For core ii the section
orientation matters: \(\kappa=-1\) and \(n\cdot\widetilde u<0\). Rational Taylor bounds give
\(\rho>1/2\) on \([-1/100,1/100]\times[19/50,41/100]\) for core i and
\(\rho>1/3\) on \([-3/5,-29/50]\times[31/50,16/25]\) for core ii.
Each fixed-point enclosure lies inside its respective rectangle.

\subsubsection{Converting flux to ordinary area}\label{b-flux-coordinates}

To apply an area-preserving normal form, absorb \(\rho\) into one coordinate.
On a small rectangle about \(m=(a_*,b_*)\) define
\[
\Psi(a,b)=\left(\int_{a_*}^a\rho(s,b)\,ds,\;b-b_*\right).
\]

The horizontal integration segment stays in the rectangle. The Jacobian
is triangular with determinant \(\rho>0\); strict monotonicity in a
also gives injectivity. Thus \(\Psi\) is an analytic coordinate map taking the
preserved flux form \(\rho\,da\wedge db\) to ordinary area. The conjugate \(F=\Psi P\Psi^{-1}\)
fixes the origin and preserves ordinary area. Changing the lower
integration limit merely composes \(\Psi\) with an area-preserving shear.

Only the second-order Taylor expansion of \(\rho\) is needed for the cubic jet
of \(\Psi\). To fix all factorial conventions, set
\[
\rho_{jk}=\frac{1}{j!k!}
\partial_a^j\partial_b^k\rho(a_*,b_*).
\]

These are Taylor coefficients, whereas derivative tensors carry no
factorial normalization. Termwise integration gives
\[
\Psi_1(m+\delta)=\sum_{j+k\leq2}
\frac{\rho_{jk}}{j+1}\delta_1^{j+1}\delta_2^k+O(|\delta|^4),
\qquad \Psi_2(m+\delta)=\delta_2.
\]

For example, the coefficients of \(\delta_1^3\) and \(\delta_1\delta_2^2\) are respectively
\((\partial_a^2\rho)/6\) and \((\partial_b^2\rho)/2\). This convention connects the computed density
derivatives to the polynomial used in normal form.

\subsubsection{What the cubic coefficient measures}\label{b-cubic}

An oriented determinant-one linear change of the new coordinates turns
DF(0) into multiplication by a unit complex number \(\lambda\). Quadratic terms
can be removed when \(\lambda^k\neq1\) for \(1\leq k\leq4\). At cubic order the surviving
resonant term gives the normal form
\[
z\longmapsto\lambda z\exp(i\gamma|z|^2)+O(|z|^4).
\]

Thus \(\arg\lambda\) is the linear rotation angle and \(\gamma\) is its first change with
squared amplitude. The invariant-circle theorem needs \(\gamma\neq0\). The
coefficient must be computed after straightening flux, since its
normalization depends on the preserved area. Multiplying that area form
by a positive constant k divides \(\gamma\) by k. We use the scaled flux form \(\omega\)
and an oriented area-normalized complex coordinate throughout; Appendix~\ref{app-normal-form} specifies the orientation and coefficient formula.

The validated return jets and the flux change give:

\begin{description}
\tightlist
\item[Core]
i
\item[\(\gamma\) in scaled flux coordinates]
{[}4.578207275,4.578207278{]}
\item[Lower bound for \(|\lambda^k-1|\), \(1\leq k\leq4\)]
0.3749
\end{description}

\smallskip

\begin{description}
\tightlist
\item[Core]
ii
\item[\(\gamma\) in scaled flux coordinates]
{[}120.3841759,122.6650401{]}
\item[Lower bound for \(|\lambda^k-1|\), \(1\leq k\leq4\)]
0.9377
\end{description}

\smallskip

The spectral bounds keep every denominator in the quadratic and cubic
normalization away from zero; the displayed nonresonance bounds hold for
both multipliers and all four powers. To bound \(\gamma\), rational affine
arithmetic preserves dependencies among repeated jet entries. For core
ii, a scalar combination of the four cubic correction terms retains
their shared coordinate dependencies before the remaining nonlinear
error is bounded. This supplies a strictly positive interval for the
actual normalized twist at the same fixed point whose period and
spectrum were certified in \S\,\ref{b-isolation}.

\subsection{Invariant circles: the local KAM step}\label{b-circles}

We use the local elliptic-point twist theorem (Moser's twist
theorem~\cite{ref31}; see also R\"ussmann~\cite{ref32}) in the following
form. An
analytic, area-preserving local diffeomorphism with an elliptic fixed
point, nonresonance through order four, and nonzero first Birkhoff
coefficient has enclosing analytic invariant circles arbitrarily near
the fixed point. They carry Diophantine rotations and can be selected as
a Cantor family whose union has positive planar measure. These are
precisely the hypotheses established in \S\,\ref{b-twist} for each core.

The following description explains the roles of the hypotheses in that
theorem and in its formalized proof. The finite normal form and
invariant curve results are described in Siegel--Moser~\cite{ref20}, \S\,23,
pp.~172--173, and \S\S\,32--34, pp.~225--245; the positive phase-space
measure conclusion appears on p.~245.

\subsubsection{Twist, small divisors, and area preservation}\label{b-twist-hypotheses}

On a small annulus, polar coordinates convert the normal form into a map
whose leading rotation varies with the radial coordinate. Rescaling the
annulus makes the analytic remainder small relative to this nonzero
twist. The estimates are made on a slightly larger complex domain so
that losses of domain under differentiation can be controlled.

For a selected Diophantine rotation \(\alpha\), the conjugacy equations have two
parts. Fourier series solve the oscillatory part: exponential decay of
analytic Fourier coefficients overcomes the polynomial lower bounds for
\(|e^{2\pi in\alpha}-1|\). Nonzero twist corrects the averaged
angular error by changing the radial location of the curve. Iterating
these corrections on nested analytic domains leaves a positive limiting
strip width and gives convergence of both the coordinate changes and
their derivatives.

Area preservation provides the remaining geometric constraint. A
positive radial graph and its image cannot be strictly nested, because
the enclosed discs have equal area. In the original section coordinates
this is the same statement with flux-weighted area. This intersection
property eliminates a residual radial translation in the iteration.
Passing to the limit in the conjugacy equation produces an embedded
analytic invariant graph carrying rotation by \(\alpha\).

\subsubsection{Why the union of circles has positive area}\label{b-positive-area}

The selected frequencies form a compact perfect set of positive measure.
To transfer this measure statement into the section, use the area
enclosed by each invariant graph as its label. The graphs are ordered
and disjoint; compactness and uniqueness in the construction give a
compact family. Twist comparison bounds the difference of two
frequencies by a constant times the difference of their area labels.
Frequency is therefore a Lipschitz function of the label, so a
positive-measure frequency set requires a positive-measure set of
labels.

The area between two ordered graphs equals the difference of their
labels. Subtracting the areas of the complementary gaps consequently
shows that the union of the graphs has positive area. The analytic flux
coordinate map transfers this conclusion to the original section, where
\(\rho\) is positive. This is the sectional measure statement needed for
physical volume.

\subsection{Suspending the circles into physical vortex tubes}\label{b-suspension}

There are four distinct steps from the return map to the flow: identify
a local first return, transfer area to volume and stability, remove the
variable return time, and compute the lifted displacement.

\subsubsection{Local first return and embedded tori}\label{b-embedded-tori}

The translated target used to define P need not be the first return to
the whole torus section, as core ii illustrates. We need only a local
disc around the core point. A flow box excludes short nonzero returns to
that disc. The remaining compact portion of the primitive core orbit
stays a positive distance from the core point. Continuous dependence
then excludes intermediate returns for initial points in a sufficiently
small disc. On this disc the selected return germ is the first return.

Choose the invariant circles of \S\,\ref{b-circles} small enough that their pullbacks and
enclosed discs stay within the common map and inverse domains. Following
each point of an invariant circle until its next return forms its
suspension. The local first-return property identifies only the initial
and final endpoints of each flight, so this suspension is an embedded
analytic two-torus. Different section circles have disjoint suspensions.

The return map preserves the disc enclosed by each circle: it is an
orientation-preserving local homeomorphism fixing the core and
preserving the boundary, so it maps the bounded enclosed component onto
itself. The mapping torus of that disc is a solid torus containing the
periodic core. Thus each suspended circle bounds the required
solid-torus neighborhood.

\subsubsection{Positive volume and orbital stability}\label{b-volume-stability}

The first-return property also makes the flow-box volume calculation
injective. If E is a measurable subset of the local section, then
\[
\operatorname{vol}_{\widetilde X}(\text{flow-out of }E)
=\int_E\tau(q)\rho(q)\,da\,db.
\]

Both the physical return time \(\tau\) and the flux density \(\rho\) have positive
lower bounds on a sufficiently small domain. The positive sectional
measure of the union of circles therefore gives positive volume of the
union of tori. Scaling back to physical coordinates multiplies volume by
\(\pi^3\).

Applying the construction on successively smaller domains gives
invariant solid-torus neighborhoods of the core inside every
sufficiently small neighborhood of it. A trajectory starting inside any
such solid torus cannot leave it. This proves orbital Lyapunov
stability, for both positive and negative time.

\subsubsection{Preserving physical time in the conjugacy}\label{b-physical-time}

An invariant circle already has an analytic coordinate \(\theta\in\mathrm R/\mathrm Z\) in which P
acts by \(\theta\mapsto\theta+\alpha\). The roof \(\tau(\theta)\), the physical time between returns, is
positive and analytic, but generally nonconstant. To remove its
variation without changing the speed of the flow, solve
\[
\tau(\theta)=\bar\tau+g(\theta+\alpha)-g(\theta),
\qquad \bar\tau=\int_0^1\tau(\theta)\,d\theta.
\]

For \(n\neq0\) the required Fourier coefficient is
\[
\widehat g_n=\frac{\widehat\tau_n}{e^{2\pi in\alpha}-1}.
\]

Analyticity gives exponential decay in the numerator; the Diophantine
condition supplies a polynomial lower bound for the denominator. Hence g
is analytic on a smaller complex strip. The map \((\theta,s)\mapsto(\theta,s+g(\theta))\)
respects the suspension identifications because \(\tau(\theta)+g(\theta)-\bar\tau=g(\theta+\alpha)\), and
it leaves translation in s unchanged. It therefore conjugates the
physical flow, preserving time, to the constant-roof suspension. The
latter is a linear flow with frequency vector \((\alpha,1)/\bar\tau\). Its frequency
ratio is Diophantine, and it is minimal and uniquely ergodic.

\subsubsection{Winding and ballistic velocity}\label{b-ballistic}

Each complete return contributes exactly the same deck vector. At the
successive return times \(t_N=\sum_{j=0}^{N-1}\tau(P^jq)\),
\[
\widetilde X(t_N)-\widetilde X(0)
=Nw+p(P^Nq)-p(q).
\]

The section term is bounded because the circle is compact. Unique
ergodicity of its rotation gives \(t_N/N\to\bar\tau\) uniformly on the circle. A
final partial flight has bounded displacement and duration, so the same
limit holds at arbitrary real times tending to infinity. Returning to
physical coordinates gives the velocity \(W/\bar\tau\) in Theorem B.1.

The certified core period lies strictly inside the return-time endpoints
used for the speed estimates. Continuity of \(\tau\) gives a neighborhood of
the same core on which those strict bounds persist. Choosing the
invariant circles inside that neighborhood bounds their mean return
times and gives the two displayed velocity intervals. This completes the
proof of Theorem B.1, with the qualitative neighborhood size stated there.

\section{Transverse heteroclinic geometry}\label{heteroclinic}

An exact connecting trajectory does not by itself determine how the
surrounding stable and unstable manifolds meet. Here those manifolds
are surfaces: their tangent planes already share the flow direction.
Transversality means that they share no second tangent direction,
equivalently that their normal lines are distinct. Following these
normals reduces the geometric question to a scalar equation, with
analytic endpoint conditions determined by the actual invariant manifolds.
The proof uses an elementary invariant cone on the short connection
and exact polynomial barriers on the long one.

\subsection{The network and its quantitative theorem}\label{c-results}

Write $V=u$ and $\Phi_t=\varphi_t$ in this section. The flat metric
and physical-time convention are those of Section~\ref{framework}.
The two representative connections lie on
\[
\gamma(s)=(3\pi/4+s,3\pi/4,3\pi/4-s).
\]

The short connection traverses \(0<s<\pi/2\) in increasing \(s\); the
long one traverses \(\pi/2<s<2\pi\) in decreasing \(s\). Applying the
affine symmetries
\[
T(x,y,z)=(z,x,y),\qquad
U(x,y,z)=(\pi/2+z,3\pi/2+y,\pi/2-x)
\]
gives twelve connections of each class. Appendix~\ref{app-connections} lists their exact
equations \(\Gamma_j(s)\) and cover endpoints; \(S_j\) and \(L_j\)
denote their short and long torus projections.

\begin{theoremCone}[24 transverse connecting trajectories] Each \(S_j\)
and \(L_j\), \(0\leq j<12\), is a nonconstant complete heteroclinic
trajectory. Along every interior point the two-dimensional analytic
unstable manifold of its initial equilibrium and the two-dimensional
analytic stable manifold of its final equilibrium meet transversely. The
24 trajectories are distinct. The torus group generated by \(T\) and
\(U\) has order 24; each class is one orbit of size twelve, with
stabilizer of order two. These assertions hold for every lifted
trajectory with its corresponding lifted endpoints.

Let \(\theta\) be the acute dihedral angle between the two tangent
planes, equivalently the acute angle between their normal lines. Their
other principal angle is zero. Along every short arc,
\[
\sin\theta\geq\frac{\sqrt2}{4}.
\]

At the following exact parameters the angles have the sharper bounds
shown:

\begin{description}
\tightlist
\item[Class]
Short
\item[Exact parameter \(s\) in \(\Gamma_j(s)\)]
\(884279719003555/1125899906842624\)
\item[\(\theta\), in degrees]
{[}77.691730792030995,77.691730793299698{]}
\end{description}

\smallskip

\begin{description}
\tightlist
\item[Class]
Long
\item[Exact parameter \(s\) in \(\Gamma_j(s)\)]
\(4421398595017775/1125899906842624\)
\item[\(\theta\), in degrees]
{[}15.267296437268329,15.267296523469508{]}
\end{description}
\end{theoremCone}

\smallskip

These rational parameters are close to \(\pi/4\) and \(5\pi/4\). The
intervals bound the angles at the specified points; they do not assert
angle minima along an arc. The theorem concerns interior points, where
the velocity is nonzero.

The proof separates into three tasks. First, the scalar line equation
identifies the complete connections, and analytic local manifolds
identify the surfaces containing them (\S\S\,\ref{c-line}--3). Second, the equation for
their normals gives cone and polynomial bounds (\S\S\,\ref{c-short}--5). Finally, the
symmetries preserve both the flow and the metric, carrying the
representative results to all 24 trajectories (\S\,\ref{c-symmetry}).

The result concerns this specified network; it does not claim to exhaust all connections of the ABC flow.

\subsection{The invariant line and physical time}\label{c-line}

Put \(e=(1,0,-1)\) and \(a=\sqrt2/2\). Direct substitution gives
\[
V(\gamma(s))=\varphi(s)e,\qquad
\varphi(s)=\sin(s+\pi/4)-a.
\]

Thus the line is invariant and the physical-time equation is simply
\(s'=\varphi(s)\). Its consecutive equilibria are
\[
\beta=\gamma(0),\qquad \alpha=\gamma(\pi/2),\qquad
\beta'=\gamma(2\pi)=\beta+2\pi e.
\]

The sign of \(\varphi\) gives the two orientations:
\[
\beta\ \xrightarrow{\ 0<s<\pi/2\ }\ \alpha,
\qquad
\beta'\ \xrightarrow{\ \pi/2<s<2\pi\ }\ \alpha.
\]

The two initial points are different lifts of the same torus
equilibrium. The explicit clock
\[
s_\varepsilon(t)=\pi+2\arctan(\varepsilon e^{-at}-1)
\]
parametrizes the short trajectory for \(\varepsilon=-1\) and the long
one for \(\varepsilon=1\). Differentiation gives
\(s_\varepsilon'=\varphi(s_\varepsilon)\), and the limits at
\(t=\pm\infty\) give the endpoints above. In particular each entire open
interval is one complete trajectory. This clock will also locate the
reflected normal directions at the same physical point in \S\,\ref{c-barriers}.

\subsection{From endpoint manifolds to a scalar normal equation}\label{c-normals}

\subsubsection{The surfaces containing the connection}\label{c-endpoint-manifolds}

At \(\beta\) the Jacobian is \(a\operatorname{Id}\) on
\(E_\beta=\{v:v_0+v_1+v_2=0\}\) and \(-2a\operatorname{Id}\) on its
normal line. At \(\alpha\) it is \(-a\operatorname{Id}\) on
\(E_\alpha=\{v:v_0-v_1+v_2=0\}\) and \(2a\operatorname{Id}\) on its
normal line. These are the unstable plane at \(\beta\) and the stable
plane at \(\alpha\).

\begin{manifoldlemma} There are analytic embedded local
disks through the equilibria, tangent to these planes, which capture
every sufficiently small bounded orbit in the appropriate time
direction. Their flow extensions contain the corresponding tails and
then the whole connecting trajectories. Tangent planes of these
extensions satisfy
\[
T_{\Phi_t(q)}W=D\Phi_t(q)(T_qW).
\]
\end{manifoldlemma}

To construct the disks, take the time-\(-1\) map at \(\beta\) and the
time-\(1\) map at \(\alpha\). Both have derivative
\(\lambda\operatorname{Id}\) on the selected plane and
\(\eta\operatorname{Id}\) on its complement, where
\(\lambda=e^{-a}<1<e^{2a}=\eta\). An analytic inverse theorem on bounded
orbit sequences produces a graph over that plane. The construction,
including the capture and convergence properties, is given in Appendix~\ref{app-endpoint-disks}.

Capture is what links this local construction to the exact line: the
endpoint tails of \S\,\ref{c-line} converge and eventually remain in the local
neighborhood, so they belong to the disks. Finite-time flow maps extend
the disks along the connections. They are analytic diffeomorphisms,
preserving the local embedding and the dimension of each tangent plane.
Periodicity supplies the disk at \(\beta'\).

For completeness, local invariance under continuous time follows from
the same capture property. A compact interval of flow times sends a
sufficiently small convergent graph orbit to uniformly small bounded
orbits. Their initial points must therefore lie on the graph.
Differentiation in time shows that the vector field is tangent;
differentiation in graph coordinates gives the displayed transport
identity. The construction uses local disks and their flow extensions,
without requiring a fixed bounded disk to be invariant for all time.

\subsubsection{Why normals are simpler than tangent planes}\label{c-normal-direction}

If \(n_0\) is a nonzero normal to \(T_qW\), the corresponding normal
along the orbit is
\[
n(t)=D\Phi_t(q)^{-T}n_0,\qquad
n'=-DV(\Phi_t(q))^Tn.
\]

It stays nonzero because the flow derivative is invertible. Since the
tangent plane contains \(e\), its normal has the form
\((\xi,\zeta,\xi)\). Substitution along \(\gamma\) reduces the
three-dimensional equation to
\[
\xi'=Q(s)\xi+P(s)\zeta,\qquad \zeta'=\sqrt2\xi,
\qquad P(s)=\sin(s+\pi/4),\quad Q(s)=\cos(s+\pi/4).
\]

The size of this pair is irrelevant to transversality; only its
direction matters. A nonzero pair has a differentiable real argument
\(\vartheta\), constructed by integrating
\((\xi\zeta'-\zeta\xi')/(\xi^2+\zeta^2)\) from an initial argument. It
satisfies
\[
\vartheta'=f(s,\vartheta),\qquad
f(s,\vartheta)=\sqrt2\cos^2\vartheta
-Q(s)\cos\vartheta\sin\vartheta-P(s)\sin^2\vartheta.
\]

Working with a real argument allows us to follow a normal through a
vertical direction without dividing by \(\xi\).

The analytic graph normals have first two coordinates \((1/3,1/3)\) at
\(\beta\) and \((1/3,-1/3)\) at \(\alpha\). Their endpoint arguments are
therefore \(\pi/4\) and \(-\pi/4\). Continuity puts the normal on a
sufficiently far endpoint tail strictly inside a cone about the relevant
argument. For each interior target, choose a finite point on that tail,
initialize the real argument there, and apply scalar comparison up to
the target. This is why the argument needs no explicit radius for the
local manifold.

\subsection{A uniform angle bound on the short connection}\label{c-short}

The short connection admits a simple geometric bound before any
polynomial computation. The unstable argument stays in
\([\pi/12,\allowbreak 5\pi/12]\) forward in time, while the stable argument stays in
\([-5\pi/12,\allowbreak -\pi/12]\) backward in time. At the boundaries the scalar
field points into the respective intervals; the finite tail points of \S\,\ref{c-normals}
supply initial values inside them.

Here are the boundary estimates. Write
\[
c_-=(2-\sqrt3)/4,\qquad c_+=(2+\sqrt3)/4.
\]

At the unstable lower and upper boundaries, respectively, the forward
fields are
\[
L=\sqrt2c_+-Q/4-Pc_-,\qquad
H=\sqrt2c_--Q/4-Pc_+.
\]

At the stable boundaries replace \(Q\) by \(-Q\) and reverse time. The
rational bounds \(7/5\leq\sqrt2\leq3/2\) and \(17/10\leq\sqrt3\leq2\)
imply \(0\leq c_-\leq3/40\), \(c_+\geq37/40\), and hence
\(L(P,\pm Q)\geq97/100\) for every real \(s\). On \(0\leq s\leq\pi/2\),
we also have \(P\geq7/10\) and \(|Q|\leq3/4\), giving
\[
H(P,\pm Q)\leq-139/400<-1/3.
\]

These strict signs prevent a first exit through either boundary.

If \(p,r\) are the two arguments, then \(p-r\in[\pi/6,5\pi/6]\).
Representatives of the normals are \(N_p=(\cos p,\sin p,\cos p)\) and
\(N_r=(\cos r,\sin r,\cos r)\), so
\[
N_p\times N_r=(\sin(p-r),0,-\sin(p-r)).
\]

Both norms are at most \(\sqrt2\) and \(\sin(p-r)\geq1/2\). Thus
\[
\sin\theta=\frac{\|N_p\times N_r\|}{\|N_p\|\|N_r\|}
\geq\frac{\sqrt2}{4}.
\]

Passing from the angle of oriented normals to the acute angle of their
lines leaves this sine unchanged.

We also need endpoint cones on the long connection. At its \(\beta'\)
end write \(s=2\pi-r\), \(0\leq r\leq1/2\). Then \(Q\geq0\) and
\(P=a(\cos r-\sin r)\geq(7/10)(7/8-1/2)=21/80\), whence
\(H(P,Q)\leq-417/3200<-1/8\). At the \(\alpha\) end, \(s=\pi/2+r\) gives
the same bounds with \(Q\) replaced by \(-Q\). These signs start the
comparison below; polynomial barriers carry the resulting enclosures
through the interior.

\subsection{Polynomial comparison and sharp angles}\label{c-barriers}

\subsubsection{How the finite comparison proves a statement about manifolds}\label{c-comparison}

For a scalar equation \(y'=F(x,y)\), a lower barrier \(b_-\) with
\(b_-'<F(x,b_-)\) and an upper barrier \(b_+\) with \(b_+'>F(x,b_+)\)
trap any solution initially between them. At a first contact, the
derivative of the difference has the wrong sign for a crossing. At a
join between two intervals, inclusion of the old terminal enclosure in
the new initial enclosure continues the same solution.

We apply this principle to the real normal argument. The barriers have
the form \(\arctan R(x)\), where \(R\) is polynomial on each rational
segment. A change of independent variable makes the comparison residual
polynomial after multiplication by a positive denominator. Positivity is
then proved exactly through Bernstein coefficients. Thus the finite
computation bounds the normal equation already derived from the analytic
manifolds, rather than an approximate orbit or a numerically chosen
plane.

\subsubsection{Transversality on the long connection}\label{c-long}

For the long branch put \(a=\sqrt2/2\), \(x=(e^{-at}-1)^{-1}\) and
\(s=2\,\pi -2\,\arctan (x)\). The inverse physical clock is
\(t=-\log (1+1/x)/a\), for \(x>0\). This chart covers \(\pi <s<2\,\pi\),
which contains the long midpoint and both sample-coordinate evaluations
needed below; the rest of the long trajectory is reached by flow
transport. In this coordinate a real normal argument satisfies
\(\frac{d\vartheta}{dx}=\frac{f(s,\vartheta)}{ax(1+x)}\). For a proposed
rational function \(R(x)\), the sign of the difference between the
derivative of \(\arctan (R(x))\) and this field at \(\arctan (R(x))\) is
the sign of
\[
x(1+x)(1+x^2)R'(x)-\bigl[2(1+x^2)-(1+2x-x^2)R(x)-(1-2x-x^2)R(x)^2\bigr].
\]

The omitted denominator is \(x\,(1+x)\,(1+x^2)\,(1+R(x)^2)\), which is
strictly positive. On each rational segment write \(x=(A+H\,u)/T\),
\(0\leq u\leq 1\), and \(R=p(u)/S\), with integer coefficients and
positive \(A,H,T,S\). Multiplication by the positive factor
\(H\,T^3\,S^2\) converts the residual into an integer polynomial. Exact
integer identities express its signed multiple in the degree-34
Bernstein basis with strictly positive coefficients. Since that basis is
nonnegative and sums to one on the closed unit interval, the required
strict residual sign holds including both segment endpoints.

Scalar comparison traps the real argument between the arctangents of the
lower and upper polynomials. It does not divide by a component of the
actual normal or assume that its slope remains in a finite chart. The
same solution is passed through all 143 segments, starting at
\(x=10^{-6}\) with bounds \([\arctan (1/4),\allowbreak \arctan (4)]\) supplied by
the endpoint cone. Endpoint inclusions, rather than equality of
successive barrier polynomials, justify each join.

The reflection \(t\mapsto -\log (2)/a-t\), together with angle negation,
gives the same equation for the \(\alpha\) argument. Its fixed point has
\(x=1+\sqrt2\) and exactly \(s=5\,\pi /4\). This irrational point is
proved to lie inside segment 142; the interior comparison theorem bounds
both the unstable argument and the negative of the stable argument in
\([\arctan (1),\allowbreak \arctan (20)]\) there. Their sum is the separation of the
two normal directions and lies strictly between zero and \(\pi\), so the
tangent planes are transverse. Invertibility of the actual flow
derivative transports transversality to every point of the long
trajectory. This step uses only invertibility: an invertible linear map
preserves the dimension of the sum of two planes. It need not preserve
their Euclidean angle. The symmetry argument in \S\,\ref{c-symmetry} transfers the result
to the other eleven long arcs.

\subsubsection{Sharp sample angles on both connections}\label{c-sample-angles}

For the short branch use \(x=\tan (s/2)\), \(0<x<1\), so that
\(x'=a\,x\,(1-x)\). The residual is now
\[
x(1-x)(1+x^2)R'(x)-\bigl[2(1+x^2)-(1-2x-x^2)R(x)-(1+2x-x^2)R(x)^2\bigr].
\]

Its denominator is again positive on the stated domain. The same exact
comparison method passes the real argument through 111 closed segments,
starting with the same rational seed and bounds. Time reflection and
angle negation give the stable argument in the reflected coordinate
\(\tan (\pi /4-s/2)\).

To obtain the sharp angle bounds, use the exact rational samples
\(\frac{884279719003555}{1125899906842624}\) and
\(\frac{4421398595017775}{1125899906842624}\). Rational Taylor bounds
for sine and cosine enclose the original and reflected tangent
coordinates separately. In particular the two coordinates are not
identified by an approximate midpoint symmetry. The exact inverse-clock
identities place the two normal planes at the same physical point. On
the terminal polynomial segment, the coefficient bound \(\sum_k k|c_k|\)
bounds the derivative on \([0,\allowbreak 1]\); this gives tight bounds throughout
each sample-coordinate box, including the irrational reflected
coordinate.

Only after these bounds confine the real arguments strictly inside
\((-\pi /2,\pi /2)\) do we take their tangents. The normal lines then
have representatives \((1,p,1)\) and \((1,-q,1)\), with certified
rational bounds on \(p,q\). Their acute Euclidean angle satisfies
\[
\cos^2\theta=\frac{(2-pq)^2}{(2+p^2)(2+q^2)}.
\]

The denominator is positive. Exact rational interval arithmetic and
Taylor bounds for the cosines of the displayed degree endpoints prove
each angle interval. Monotonicity of cosine on \([0,\allowbreak \pi /2]\) justifies
the conversion; degrees mean exactly \(180\,\theta /\pi\). This proves
both numerical rows at their specified samples. The normal equation was
derived from the invariant manifolds in \S\,\ref{c-normals}, so these are angles between
their tangent planes.

\subsection{Symmetry, distinctness, and all lifts}\label{c-symmetry}

For an affine symmetry \(G\), write \(M_G=DG\) for its constant
orthogonal linear part. Direct trigonometric identities give
\(V(Tq)=M_TV(q)\) and \(V(Uq)=M_UV(q)\). Both maps preserve the period
lattice, so they induce torus diffeomorphisms. ODE uniqueness gives
\(G\Phi_t=\Phi_tG\) for every word G and every physical time t. Composing the
affine generators gives the order-24 group, the table in Appendix~\ref{app-connections}, and
its identities for every s.

Set \(H_j=G_j-2\pi k_j\). It is still a commuting affine isometry and
\(H_j\gamma(s)=\Gamma_j(s)\) for all real s. It carries the complete short and long
trajectories of \S\,\ref{c-line} to \(S_j\) and \(L_j\), respectively.

A unit coordinate of \(w_j\) makes \(\Gamma_j\) injective modulo the lattice on
\([0,2\pi)\). Thus its short and long intervals have disjoint images. The
twelve ordered torus endpoint pairs in the table are distinct; if two
complete trajectories from different rows intersected, flow uniqueness
would identify them and force identical endpoint limits. Therefore the
24 specified trajectories are distinct. The group action preserves
normalized s modulo deck translation. It is transitive on the twelve
lines, hence on each class. An element fixes a long arc exactly when it
fixes the same ordered endpoint pair and its short complement.
Orbit-stabilizer gives order two for both stabilizers.

Differentiating equivariance conjugates the endpoint Jacobians. The
image under \(H_j\) of an analytic local endpoint germ has the prescribed
tangent space and contracting dynamics in the selected time direction.
The invariant-germ uniqueness of \S\,\ref{c-endpoint-manifolds} and
Appendix~\ref{app-endpoint-disks} identifies it with
the endpoint germ. Flow commutation identifies its extensions along both
arcs. The long initial germ is carried to \((\pi/4)b_j+2\pi w_j\); the final
germ is at \((\pi/4)a_j+2\pi\ell_j\). These deck corrections cannot be dropped on
the cover.

Write \(M_j=M_{G_j}\) and let \(E_u,E_s\) be the unstable and stable
tangent planes at a representative point \(\gamma(s)\). The transported
tangent planes are \(M_jE_u\) and \(M_jE_s\). Orthogonality of \(M_j\)
preserves their Euclidean angle and sends the exact recorded sample to
\(\Gamma_j(s_{\rm class})\), where \(s_{\rm class}\) is the
corresponding exact sample parameter of Theorem C.1. This transfers both
sharp bounds and the uniform short bound. It also transfers the
full-open-orbit transversality. Other lifts differ by deck translations
whose derivatives are the identity. This proves Theorem C.1.

\section{Formalization and reproducibility}\label{verification}

The companion proof release at \leanrepo{} supplies the complete Lean developments,
pinned toolchains and dependencies, exact input data, and verification
evidence. The mathematical developments include the analytic physical
flow, genuine return maps, covering and derivative estimates, Cantor
conjugacy, hyperbolic splitting, physical entropy and invariant measures;
the periodic-core development includes orbit isolation, flux straightening,
cubic normalization, invariant-circle families and their physical suspension;
the heteroclinic development includes analytic endpoint manifolds,
normal transport, exact barrier comparisons, and the affine group action.
There are no admitted proofs in the release statements. The recorded
axiom dependencies are propositional extensionality, classical choice,
and quotient soundness.

The two release entry points are
\leanfile{ABCFlowPaper1Release.lean}{\texttt{ABCFlow\allowbreak{}Paper1\allowbreak{}Release.\allowbreak{}lean}}
and
\leanfile{ABCFlowPaper41Release.lean}{\texttt{ABCFlow\allowbreak{}Paper41\allowbreak{}Release.\allowbreak{}lean}}.
Their source names are retained for reproducibility; they are components
of the proof release accompanying this one manuscript. They must be
built and audited in their separately certified environments, rather
than combined into a new umbrella import. Appendix~\ref{app-concordance}
maps the manuscript results to their declarations.
The proof-release
build instructions specify the pinned configuration and audit commands.

The released proof environment was rebuilt from a clean copy, with no
build cache, using Lean toolchain v4.32.0 and Mathlib commit
\texttt{81a5d257c8e410db227a6665ed08f64fea08e997}. The Lean kernel checks
every declaration as it is compiled, and no source file disables that
check. The release audits find only \texttt{propext},
\texttt{Classical.\allowbreak{}choice} and \texttt{Quot.\allowbreak{}sound}
among the 1092992 local declarations of
\texttt{ABCFlow\allowbreak{}Paper1\allowbreak{}Release} and the 272542
local declarations of
\texttt{ABCFlow\allowbreak{}Paper41\allowbreak{}Release}. No proof file defines tactics, elaborators or macros. All 19706 modules
of the environment were also replayed in the Lean kernel with
\texttt{leanchecker}. The source digest
and the full verification record are in the file \texttt{VERIFY.md} of
the repository.

The finite certificate layer is also explicit. Programs propose validated
enclosures or polynomial data; the formal development checks the required
bounds, signs and application to the analytic constructions. For the
heteroclinic barriers, these checks consist of integer polynomial
identities, positive Bernstein coefficients and rational endpoint
comparisons. The appendices describe the actual domains and conventions
needed to interpret the certificates mathematically.

The integrated exposition retains the certified mathematical sources.
The numerical input tables, exact output intervals and theorem-to-source
correspondences permit the quantitative conclusions to be traced to those
sources.
The source release, rather than a newly combined Lean environment,
is the reproduction object.

\appendix

\section{Exact horseshoe geometry and validation domains}\label{app-chaos-data}

The eight rectangles are defined by the hexadecimal centers and
exit/entry vectors in
\leanfile{data/03_covering.json}{the
covering data}. Each hexadecimal number denotes its exact binary
rational value. The section height is the real number \(\pi\). The geometry
file has SHA-256
\texttt{9\allowbreak{}8\allowbreak{}5\allowbreak{}c\allowbreak{}4\allowbreak{}c\allowbreak{}5\allowbreak{}8\allowbreak{}e\allowbreak{}0\allowbreak{}d\allowbreak{}8\allowbreak{}9\allowbreak{}1\allowbreak{}0\allowbreak{}9\allowbreak{}a\allowbreak{}e\allowbreak{}f\allowbreak{}4\allowbreak{}9\allowbreak{}9\allowbreak{}e\allowbreak{}0\allowbreak{}5\allowbreak{}e\allowbreak{}7\allowbreak{}e\allowbreak{}a\allowbreak{}e\allowbreak{}7\allowbreak{}c\allowbreak{}f\allowbreak{}2\allowbreak{}e\allowbreak{}f\allowbreak{}6\allowbreak{}6\allowbreak{}a\allowbreak{}6\allowbreak{}6\allowbreak{}e\allowbreak{}6\allowbreak{}c\allowbreak{}e\allowbreak{}9\allowbreak{}d\allowbreak{}2\allowbreak{}3\allowbreak{}7\allowbreak{}e\allowbreak{}7\allowbreak{}d\allowbreak{}d\allowbreak{}c\allowbreak{}1\allowbreak{}7\allowbreak{}2\allowbreak{}3\allowbreak{}b\allowbreak{}b\allowbreak{}4\allowbreak{}b\allowbreak{}f}.
The hash identifies the data file; its exact coordinates fix the
rectangles.

\textbf{Cover versus torus.} The covering machinery is planar and lives
on the cover. Each h-set has a fixed representative in the plane
\(z=\pi\).
The representatives need not lie in a common fundamental domain: deck
translations commute with the lifted flow, and each h-set injects into
\(\mathbb T^3\). Each leg records \emph{two
distinct} integer data:
\texttt{map.\allowbreak{}lattice\_\allowbreak{}offset},
a 2-vector which together with the z-winding
\(w_z=1\)
(all nine legs cross exactly one z-period) fixes the deck translation
defining the certified leg map

\[
\hat g_{\mathrm{leg}} := T_{-2\pi\cdot(m_x, m_y, 1)} \circ (\text{section-to-section map of the
lifted flow}),
\]
and
\texttt{map.\allowbreak{}winding},
the lattice drift in the trajectory convention used for the rotation
vectors of Theorem A.2. These conventions coincide on two of the nine legs
(\(N_0\to N_0\),
\(M_0\to M_1\))
and differ on the other seven. Every covering condition in the
certificate concerns
\(\hat g_{\mathrm{leg}}\).
Summing either convention around a complete loop gives the same
displacement:
\(2\pi(-1,1,1)\)
for the short loop and
\(2\pi(-6,8,8)\)
for the long loop.

\subsection{Validation domains}\label{app-validation-domains}

\textbf{Quantitative return estimates} (worst case over all nine legs):
entry-strip clearance
\texttt{0.5484010819029745};
oriented exit overshoot
\texttt{2.6790333939088202};
crossing-window speed lower bound
\texttt{1.0271527154160695};
\(\dot z\ge1.1023890\)
on \(N_0\) and
\(\dot z\ge1.0966\)
on every h-set; smallest classified corridor slacks
\texttt{0.014076005680455416}
and
\texttt{0.0029245901127303852}.
These are outward lower bounds computed from the native binary
endpoints. The corridor bounds refer to the classified post-start and
pre-window pieces defined below; they do not assert positive clearance
uniformly up to departure or arrival. These estimates follow from
validated enclosures of the flow and its variational equation. The
global derivative bounds
\(\|Du\|\le\sqrt2\)
and
\(\|D^2u\|\le1\)
control the remainders. Near departure, preserving dependence on the
source coordinates and using
\(z''=\cos y\cos z-\sin x\sin z\)
bounds the height; subsequent trajectory enclosures and signed endpoint
estimates control the rest of each flight. The entry estimate holds on
the entire closed source square, and the oriented exit estimate holds on
both closed exit faces of every leg. Section-speed bounds hold on the
entire closed parallelograms.

The time-piece domains are specific to each integration source box. Its
validated solution curve is evaluated on eight closed subintervals of
each integration step. The lower corridor slack holds on every piece
after the initial piece, through the stopping step (including
post-arrival pieces). The upper slack holds on the pieces classified
wholly below the target before the crossing window opens. The speed
bound holds on consecutive crossing-window pieces before the first piece
lying wholly above the target, or through the stop endpoint if there is
no such closing piece. Shared closed endpoints leave no gap. This
classification specifies the domains of the two corridor slacks and the
crossing-window speed bound.

\textbf{Event-window speed.} On each of the nine event windows used by
the formal return construction, every point of the entire closed source
square and every time in that closed window satisfy
\(\dot z>1.09\),
including at the return. These windows and the classified integration
pieces above are separate time domains; each speed estimate applies on
its stated domain. The positive lower return-time bound from the common
flight-time brackets is
\(\tau_{\min}\ge8.491755342\).

The common per-edge flight-time bounds are in
\leanfile{data/declared_brackets.json}{the
flight brackets}. Their maximum upper endpoint is
\texttt{23.520849252},
attained on
\(M_1\to M_2\).
They imply
\(8\le\tau_\Sigma\le24\)
as used in the formal suspension-entropy construction. The interval
hulls of return derivatives cover whole source squares: eight legs use
four closed cells, while
\(M_0\to M_1\)
uses one whole-square enclosure. The alternative slope estimates in the
paper apply to
\(M_{-2}\to M_{-1}\)
and
\(M_2\to M_3\)
(indices 3 and 7 in the zero-based edge order).

\subsection{Exact entropy arithmetic}\label{app-entropy-arithmetic}

For
\(m=100000000\),
the words of length \(16m\)
with \(3m\) long symbols have cost
\(3mU_b+13mU_a=58799697324.3\le B\),
where
\(B=58799697325\).
The logarithmic lower bound in Section~\ref{a-time} of the paper is evaluated as
follows.

The rational log bounds
\(0.693147180559<\log2<0.693147180560\),
\(\log3<1.098612288669\),
\(\log13<2.564949357462\),
and
\(\log(1600000001)<32\cdot0.693147180560\)
make this lower bound exceed
\(0.01313142\,B\)
by
\(3504050867013/6250000000>0\).
They follow from the positive series for
\(\log((1+z)/(1-z))\)
and its geometric tail, using
\(z=1/3\)
(14 terms),
\(z=1/2\)
(24 terms), and
\(z=5/21\)
(12 terms) for
\(\log(13/8)\).
Exact interval arithmetic also gives
\(M_+\le15.891927403387943\)
and
\((\log\lambda_A)/M_+\in[0.013131396999790547,\allowbreak0.013131396999790702]\).
The coarser common-roof estimate is
\((\log\lambda_A)/\tau^+\ge0.2086832078/23.520849252>0.00887226>0.00887\).
The direct entropy bound is greater than
\(0.01313142\),
and the measure bound greater than
\(0.01313139\);
both imply
\(0.0131\).

\section{Metric-to-topological entropy comparison}\label{app-entropy}

\begingroup
\setcounter{equation}{0}\renewcommand{\theequation}{B.\arabic{equation}}%
\begin{proposition*}[metric-to-topological comparison] Let \(X\) be a
compact metric space, \(T:X\to X\) continuous, and \(\mu\) a \(T\)-invariant Borel
probability. Then
\[
h_\mu(T)\le h_{\rm top}(T),
\]
with values in \([0,+\infty]\).
Neither invertibility nor ergodicity is assumed.
\end{proposition*}

This is the easy half of the variational principle
(Goodwyn~\cite{ref33}; Walters~\cite[Theorem~8.6]{ref34}); the proof below
is included for completeness.

\textbf{Conventions.} All logarithms are natural, with
\(0\log0=0\).
For a Borel measurable observable \(\xi:X\to J\) into a finite nonempty discrete
alphabet \(J\), let
\(\xi_n(x)=(\xi(x),\xi(Tx),\ldots,\xi(T^{n-1}x))\)
and
\(H_\mu(\xi_n)=-\sum_w\mu(\xi_n=w)\log\mu(\xi_n=w)\).
Set
\[
h_\mu(T,\xi)=\inf_{n\ge1}\frac{H_\mu(\xi_n)}{n},\qquad
h_\mu(T)=\sup_{\xi\ \text{finite measurable}}h_\mu(T,\xi).
\]

The infimum is the ordinary entropy-rate limit: invariance gives
\(H_\mu(\xi_{n+m})\le H_\mu(\xi_n)+H_\mu(\xi_m)\).
For fixed \(k\), write
\(n=qk+r\),
\(0\le r<k\),
and bound the remainder by
\(r\log|J|\).
This shows that the limsup of
\(H_\mu(\xi_n)/n\)
is at most
\(H_\mu(\xi_k)/k\);
its liminf is at least the displayed infimum. Taking the infimum over \(k\)
proves equality. Every finite Borel partition is represented by such an
observable; empty labels are harmless. Completing the measure does not
change entropy: every finite completed-measurable observable has a Borel
version equal almost everywhere, and preservation makes all their
finite-name distributions equal.

For \(n\ge1\)
and \(\rho>0\), put
\(d_n(x,y)=\max_{0\le i<n}d(T^ix,T^iy)\).
Let
\(N(n,\rho)\)
be the least number of open
\(d_n\)-balls of radius \(\rho\),
centered in \(X\), that cover \(X\). The probability assumption makes \(X\)
nonempty, and continuity and compactness give
\(1\le N(n,\rho)<\infty\);
a minimum is attained because the possible finite cardinalities form a
nonempty subset of the positive integers. We use
\[
h_{\rm top}(T)=\sup_{\rho>0}\,\limsup_{n\to\infty}\frac{\log N(n,\rho)}{n}.
\]

This agrees with topological cover entropy: the strict metric entourages
form a cofinal basis of the uniformity, and at such an entourage
\(N(n,\rho)\)
is exactly the dynamical-cover minimum cardinality. Upper exponential
growth of this positive finite sequence is the displayed limsup.

\begin{proof} Fix \(\xi\) and
\(\varepsilon>0\). Write
\(p_j=\mu(\xi=j)\).
For finite observables \(U,V\) into \(J\), conditional entropy is
\(H(U\mid V)=H(U,V)-H(V)\).
It is a continuous function of the finitely many joint probabilities,
since
\(-s\log s\)
is continuous on
\([0,1]\).
At the diagonal law
\(q_{(a,b)}=p_a\mathbf 1_{a=b}\)
it is zero. If \(U\) has law \(p\), then each entry of its joint law with \(V\)
differs from that diagonal law by at most
\(\mu(U\ne V)\):
the two indicators agree wherever \(U=V\). Consequently there is one
\(\delta>0\), depending only on
\(\xi\)'s law and \(\varepsilon\), such that
\begin{equation}\label{app-entropy-eq1}
\operatorname{law}(U)=p\ \text{and}\ \mu(U\ne V)<\delta
\quad\Longrightarrow\quad H(U\mid V)<\varepsilon.
\end{equation}

By inner regularity of finite Borel measures on compact metric spaces,
choose compact sets
\(K_j\subseteq\{\xi=j\}\)
with
\(\mu(B)<\delta\),
where
\(B=X\setminus\bigcup_jK_j\).
Distinct nonempty \(K_j\) are disjoint compact sets, so their distances
have a positive minimum. Choose one
\(\rho>0\) with
\(2\rho<d(x,y)\)
whenever \(x,y\) belong to distinct cores. If fewer than two cores are
nonempty, any positive \(\rho\) meets this condition. The cores and \(\rho\) are now
fixed before choosing \(n\).

For each
\(n\ge1\), take
a minimum cover with centers
\(c_1,\ldots,c_N\),
\(N=N(n,\rho)\).
Let \(\beta(x)\) be the least index of a ball containing \(x\). Its fibres are
Borel: each is an open Bowen ball minus the union of the preceding
balls. Thus \(\beta\) is a measurable observable with at most \(N\) values, and
\(d(T^ix,T^ic_{\beta(x)})<\rho\)
for every
\(0\le i<n\).

For each center \(b\) and time \(i\), assign a label
\(D_i(b)=j\)
if the \(\rho\)-ball around
\(T^ic_b\)
meets \(K_j\), and assign a fixed default label if it meets no core. Such a
\(j\) is unique: two distinct cores meeting that ball would have points at
distance less than \(2\rho\). Therefore,
whenever
\(T^ix\in K_j\),
the selected ball forces
\(D_i(\beta(x))=j=\xi(T^ix)\).
In particular,
\[
\{\xi\circ T^i\ne D_i\circ\beta\}\subseteq(T^i)^{-1}(B).
\]

Invariance gives
\(\mu((T^i)^{-1}(B))=\mu(B)<\delta\)
and
\(\operatorname{law}(\xi\circ T^i)=p\).
Hence \eqref{app-entropy-eq1} gives
\(H(\xi\circ T^i\mid D_i\circ\beta)<\varepsilon\)
at every coordinate. The finite Shannon chain rule and reduction of
conditional entropy under additional conditioning now yield
\begin{equation}\label{app-entropy-eq2}
\begin{split}
H_\mu(\xi_n)
&\le H(\beta)+H(\xi_n\mid\beta)\\
&\le\log N+\sum_{i<n}H(\xi\circ T^i\mid\beta)\\
&\le\log N+\sum_{i<n}H(\xi\circ T^i\mid D_i\circ\beta)\\
&\le\log N(n,\rho)+n\varepsilon.
\end{split}
\end{equation}

These finite-entropy rules follow from the chain rule obtained by
expanding the joint probabilities and concavity of the Shannon entropy
of a finite probability vector: a conditional law under less information
is a convex combination of the laws under more information. Concavity
gives the conditioning inequality; the uniform law maximizes entropy on
\(N\) labels, giving
\(H(\beta)\le\log N\).
This proves \eqref{app-entropy-eq2}.

Writing
\(h=h_\mu(T,\xi)\),
the definition of \(h\) and \eqref{app-entropy-eq2} imply, for all \(n\),
\(h-\varepsilon\le\log N(n,\rho)/n\).
Since the same \(\rho\) works for every \(n\),
\[
h-\varepsilon\le\liminf_{n}\frac{\log N(n,\rho)}{n}
\le\limsup_{n}\frac{\log N(n,\rho)}{n}\le h_{\rm top}(T).
\]

If
\(h_{\rm top}(T)=+\infty\),
the claimed partition bound is immediate; otherwise let \(\varepsilon\) decrease to
zero. Taking the supremum over all finite measurable \(\xi\) gives
\(h_\mu(T)\le h_{\rm top}(T)\)
in the extended nonnegative reals. In particular, if full metric entropy
is infinite, the conclusion forces topological entropy to be infinite.
\end{proof}

The proof uses only forward iterates and measure preservation. It
applies to noninvertible/nonergodic maps and to probabilities with atoms
or without full support. It allows singleton alphabets and empty
individual cores. The radius may depend on \(\xi\) and \(\varepsilon\); it never depends on
\(n\).

For the application above, take
\(X=\widehat S\),
\(T=\varphi_1|_{\widehat S}\)
and the existing normalized physical probability. This is a continuous
map on the compact physical tube preserving that probability, so the
proposition applies without time-one ergodicity. The ambient time-one
map has at least this topological entropy by restriction monotonicity.
The same section measure still has
\(0<M\le M_+\);
no equality of these two means is used. The ambient physical probability
is the inclusion pushforward of the tube probability. A finite Borel
observable on the closed tube extends to the torus by assigning a fixed
label outside it; restriction gives the reverse operation. All
finite-name distributions agree, so the full ambient and tube metric
entropies are equal.
\endgroup

\section{Periodic-core input conventions and validated jets}\label{app-periodic-data}

Space is scaled by \(X=\pi\widetilde X\), and physical time is unchanged. The binary64
tokens in the manuscript's source-domain table denote the corresponding
exact binary rational values. The rectangle \(B=m_0+[-r,r]^2\) uses exact
real addition, with no additional rounding of its endpoints. In
particular the section constant for core ii is
1793108191637563/1125899906842624, rather than the decimal rational
1.5926. Numerical result intervals in the manuscript are outward bounds
checked by rational comparisons.

The actual binary64 domain constants and their uniqueness statements are
in
\leanfile{ABCFlow/CoreIOriginalBoxStatement.lean}{CoreIOriginalBoxStatement.lean}
and
\leanfile{ABCFlow/CoreIIOriginalBoxStatement.lean}{CoreIIOriginalBoxStatement.lean}.
These files give direct definitions or imports of the exact domains, so
there is no need to reconstruct an input from a displayed approximation.

The density derivatives in
\leanfile{ABCFlow/KAMFluxDensityDerivatives.lean}{KAMFluxDensityDerivatives.lean}
and the multilinear formulas in
\leanfile{ABCFlow/KAMFluxTensorFormulas.lean}{KAMFluxTensorFormulas.lean}
are raw derivatives. The manuscript's polynomial coefficient
\(\rho_{jk}=(\partial_a^j\partial_b^k\rho)/(j!k!)\) includes Taylor
factorials. The fixed lower integration limit in the flux primitive is
held constant under differentiation;
\leanfile{ABCFlow/KAMFluxPrimitiveJetBasis.lean}{KAMFluxPrimitiveJetBasis.lean}
proves the resulting basis derivative identities. In particular the
third a derivative of the primitive is \(\partial_a^2\rho\), giving the polynomial
coefficient \((\partial_a^2\rho)/6\).

\subsection{Validated flights and event derivatives}\label{app-validated-jets}

For elliptic core ii the closing-equation derivative bound uses 199
validated steps carrying position remainders and both source tangent
columns over the full source rectangle and common time window. Core i's
corresponding uniqueness enclosure uses 104 validated steps, after
position bounds have confined all candidate zeros to the smaller source
rectangle described in \S\,\ref{b-closing}.

For cubic return jets, core i uses 26 validated higher-derivative
quarter-flight steps followed by the exact reversible quarter-to-return
conversion. Core ii uses 199 steps on its full source cube, ending at
the exact nominal time 1238586462633/100000000000. First, second, and
third directional derivatives are carried together with position. Signed
time padding and implicit event differentiation convert fixed-time jets
into jets of the variable-time return. The nominal integration endpoint
is therefore distinct from the orbit's actual return time.

The jets are conjugated by the flux coordinate change and then by the
oriented, determinant-one linear coordinate in Appendix~\ref{app-normal-form}. Rational
affine bounds retain shared input dependencies. The final twist
intervals are bounds for this actual normalized return map, not for the
uncorrected section-coordinate polynomial.

\section{The normalized cubic coefficient}\label{app-normal-form}

This appendix specifies the convention behind the intervals in \S\,\ref{b-cubic}. Put
\(M=DF(0)\) after flux straightening and choose its unit eigenvalue \(\lambda\) so
that \(\sigma=-M_{12}\,\mathrm{Im}\,\lambda>0\), with matrix indices numbered 1,2. The
real-linear complex coordinate
\[
z=\frac{(\lambda-M_{22})v_1+M_{12}v_2}{\sqrt\sigma}
\]
has determinant one and sends M to multiplication by \(\lambda\). This fixes both
the area scale and multiplier orientation. In this coordinate, write the
Taylor expansion, with coefficients of the displayed monomials, as
\[
F(z)=\lambda z+\sum_{j+k=2}c_{jk}z^j\bar z^k
+\sum_{j+k=3}d_{jk}z^j\bar z^k+O(|z|^4).
\]

The quadratic change \(h_2\) has coefficients
\[
\begin{aligned}
b_{20}&=\frac{c_{20}}{\lambda^2-\lambda},&
b_{11}&=\frac{c_{11}}{1-\lambda},&
b_{02}&=\frac{c_{02}}{\bar\lambda^2-\lambda}.
\end{aligned}
\]

Comparing degrees two and three in
\[
F\circ(\mathrm{id}+h_2+h_3)
=(\mathrm{id}+h_2+h_3)\circ(\lambda z+g_3)
\]
where \(h_j\) is homogeneous of degree j and \(g_3\) is the remaining cubic
term, gives the resonant cubic coefficient and the twist:
\[
\begin{aligned}
d_{21}^*&=d_{21}+2c_{20}b_{11}+c_{11}b_{20}
+c_{11}\overline{b_{11}}+2c_{02}\overline{b_{02}},\\
\gamma&=\operatorname{Im}(\bar\lambda d_{21}^*).
\end{aligned}
\]

Nonresonance determines the quadratic removal uniquely. At degree three,
only \(z^2\bar z\) is resonant; the symplectic finite normal form gives
\(\mathrm{Re}(\bar\lambda d^*_{21})=0\) and hence \(\lambda z
\exp(i\gamma|z|^2)+O(|z|^4)\). Invariance of the
resonant coefficient identifies the computed \(\gamma\) with the coefficient in
that normal form. Thus the numerical calculation verifies precisely the
twist hypothesis used in \S\,\ref{b-circles}.

\section{Exact equations and endpoints of the heteroclinic network}\label{app-connections}

Define \(\Gamma_j(s)=(\pi/4)b_j+s w_j\). Words in \(T,U\) act rightmost
first. The integer columns specify
\[
G_j\gamma(s)=\Gamma_j(s)+2\pi k_j,\qquad
\Gamma_j(\pi/2)=(\pi/4)a_j+2\pi\ell_j.
\]

\begin{center}\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{rllllll}\toprule
$j$ & Word $G_j$ & $b_j$ & $w_j$ & $a_j$ & $k_j$ & $\ell_j$ \\\midrule
0 & UUTTU & (3,3,3) & (0,\textminus1,1) & (3,1,5) & (\textminus1,1,\textminus1) & (0,0,0) \\
1 & TUTT & (7,5,1) & (0,1,\textminus1) & (7,7,7) & (\textminus1,0,1) & (0,0,\textminus1) \\
2 & TTU & (1,7,5) & (0,\textminus1,\textminus1) & (1,5,3) & (1,\textminus1,0) & (0,0,0) \\
3 & UT & (5,1,7) & (0,1,1) & (5,3,1) & (0,1,\textminus1) & (0,0,1) \\
4 & UTTUU & (3,3,3) & (\textminus1,1,0) & (1,5,3) & (0,0,\textminus2) & (0,0,0) \\
5 & UTT & (5,1,7) & (1,\textminus1,0) & (7,7,7) & (0,1,\textminus1) & (0,\textminus1,0) \\
6 & UU & (1,7,5) & (\textminus1,0,1) & (7,7,7) & (0,1,\textminus1) & (\textminus1,0,0) \\
7 & id & (3,3,3) & (1,0,\textminus1) & (5,3,1) & (0,0,0) & (0,0,0) \\
8 & TTUUT & (7,5,1) & (1,0,1) & (1,5,3) & (1,\textminus1,0) & (1,0,0) \\
9 & TUUTT & (5,1,7) & (\textminus1,0,\textminus1) & (3,1,5) & (\textminus1,0,1) & (0,0,0) \\
10 & TTUT & (1,7,5) & (1,1,0) & (3,1,5) & (1,\textminus1,0) & (0,1,0) \\
11 & TU & (7,5,1) & (\textminus1,\textminus1,0) & (5,3,1) & (\textminus1,0,1) & (0,0,0) \\
\bottomrule\end{tabular}\end{center}

\smallskip

The short trajectory \(S_j\) is the torus projection of
\(\Gamma_j((0,\pi/2))\), oriented in increasing \(s\). Its endpoints on
the cover are \(\Gamma_j(0)\) and \(\Gamma_j(\pi/2)\). The long
trajectory \(L_j\) projects \(\Gamma_j((\pi/2,2\pi))\), oriented in
decreasing \(s\); its initial endpoint is
\(\Gamma_j(2\pi)=(\pi/4)b_j+2\pi w_j\). Keeping this deck displacement
specifies the correct unstable manifold on the cover.

\section{Analytic endpoint disks from bounded orbits}\label{app-endpoint-disks}

Work in split coordinates \(E\times\mathbb R\), where E is the selected
two-dimensional plane and the derivative is
\((\lambda  \mathrm{Id} ,\eta  \mathrm{Id} )\). For bounded sequences
\((u_n,v_n)\), the linear operator
\[
(u,v)\longmapsto\bigl(u_0,(u_{n+1}-\lambda u_n)_{n\geq0},(v_{n+1}-\eta v_n)_{n\geq0}\bigr)
\]
is a continuous linear isomorphism. The stable recurrence is solved
forward; the unstable recurrence is solved backward using the
contraction \(\eta ^{-1}\). The coordinatewise lift of the analytic time
map is analytic on a uniform sequence neighborhood. Applying the
analytic inverse theorem to its recurrence residual therefore produces a
unique small bounded orbit for each sufficiently small stable initial
coordinate. Its initial unstable coordinate defines an analytic graph
\(v=h(u)\), with \(h(0)=0\) and \(Dh(0)=0\). Shifting the sequence
proves local invariance of this same graph. For any \(\lambda <q<1\),
shrinking the graph neighborhood gives a bound \(C\,q^n\,\|u\|\) on the
ambient iterates. The analytic graph chart has injective derivative and
a continuous coordinate inverse, hence is an embedded local disk tangent
to the stated plane. Exact linearization of its internal dynamics is not
needed.

Every sufficiently small bounded orbit of the time map is captured by
this graph. Consequently every orbit converging to the equilibrium has a
tail in this same disk. Conversely its sufficiently small graph points
converge geometrically. Compactness of a unit interval of flow times
makes the remaining fractional-time motion uniformly small, proving
continuous time convergence. The full stable or unstable basin is
exactly the flow saturation of the disk; this characterizes the full
basin.

\section{Heteroclinic certificate encodings}\label{app-heteroclinic-data}

The principal namespaces are
\leanfile{ABCFlow/BankASampleAngles.lean}{BankASampleAngles}
(sharp sample angles),
\leanfile{ABCFlow/BankAUniformManifoldAngles.lean}{BankAUniformManifoldAngles}
(uniform short bound and lifts),
\leanfile{ABCFlow/BankATorusTrajectories.lean}{BankATorusTrajectories}
(24 distinct complete trajectories), and
\leanfile{ABCFlow/BankASymmetryArcs.lean}{BankASymmetryArcs}
(the affine group action).

The exact sample encodings are:

\begin{description}
\tightlist
\item[Class]
Short
\item[Binary64 hexadecimal encoding]
0x1.921fb54442d18p-1
\item[Exact rational]
884279719003555/1125899906842624
\end{description}

\smallskip

\begin{description}
\tightlist
\item[Class]
Long
\item[Binary64 hexadecimal encoding]
0x1.f6a7a2955385ep+1
\item[Exact rational]
4421398595017775/1125899906842624
\end{description}

\smallskip

These denote exact rationals, not intervals around the displayed
floating-point values. The proof evaluates the original and reflected
coordinates separately. The long comparison has 143 segments and the
short comparison has 111; the degree-34 Bernstein identities prove the
required signs on closed segments, including endpoints.

\section{Theorem-to-source concordance}\label{app-concordance}

\subsection{Chaos, complexity and invariant probability}\label{app-chaos-concordance}

The entry library is
\leanfile{ABCFlowPaper1Release.lean}{ABCFlowPaper1Release.lean}.
Its axiom dependencies are
\texttt{propext},
\texttt{Classical.\allowbreak{}choice},
and
\texttt{Quot.\allowbreak{}sound}.
The following entry points identify the mathematical results without
requiring the reader to reconstruct them from the source organization.

\begin{description}
\tightlist
\item[Paper result]
Theorem A.1, Cantor conjugacy and flow splitting
\item[Formal entry point]
\texttt{ActualHorseshoeRelease.\allowbreak{}cantor\_\allowbreak{}flow\_\allowbreak{}horseshoe}
\end{description}

\smallskip

\begin{description}
\tightlist
\item[Paper result]
Theorem A.1, direct entropy bound
\item[Formal entry point]
\texttt{entropy\_\allowbreak{}gt\_\allowbreak{}01313142}
\end{description}

\smallskip

\begin{description}
\tightlist
\item[Paper result]
Theorem A.2, least-period count
\item[Formal entry point]
\texttt{ExponentialStreamlines.\allowbreak{}exists\_\allowbreak{}many\_\allowbreak{}streamlines\_\allowbreak{}with\_\allowbreak{}least\_\allowbreak{}period}
\end{description}

\smallskip

\begin{description}
\tightlist
\item[Paper result]
Theorem A.3, real-flow invariant ergodic probability
\item[Formal entry point]
\texttt{PhysicalClassicalEntropy.\allowbreak{}certified\_\allowbreak{}ergodic\_\allowbreak{}physical\_\allowbreak{}entropy}
\end{description}

\smallskip

The return-time correction in Section~\ref{a-hyperbolicity} uses
\texttt{ReturnDerivativeLift.\allowbreak{}lean},
\texttt{ContractingCohomology.\allowbreak{}lean},
and
\texttt{ExpandingCohomology.\allowbreak{}lean}.
The full-section conjugacy used to transport the Parry measure is
established in
\texttt{ActualHorseshoeIntegration.\allowbreak{}lean};
\texttt{PhysicalChartIdentification.\allowbreak{}lean}
identifies its chart system with the physical section system defined
here. The formal measure theorem also proves the more general
construction of an ergodic probability lift through an onto factor, by
choosing an extreme invariant lift. Here the conjugacy allows direct
transport of the Parry measure and preserves invariance, ergodicity, and
entropy.

The formal suspension formula is proved for every invariant probability
on the section, including nonergodic probabilities and infinite entropy.
The bounds
\(8\le\tau_\Sigma\le24\)
permit a unit-time tower construction whose induced integer roof has
mean M before normalization. Circle and tower entropy identities give
the physical-time formula. For Theorem A.3 only the ergodic probability
constructed in the paper is needed.

\subsection{Periodic cores, twist and physical KAM families}\label{app-kam-concordance}

All names in the following table are in the
\texttt{ABCFlow}
namespace. Each source link leads to the corresponding theorem or its
definitions.

\begin{description}
\tightlist
\item[Manuscript result]
Theorem B.2: unique hyperbolic shooting orbit, period and spectrum
\item[Formal theorem or source]
\texttt{HyperbolicWide.\allowbreak{}original\_\allowbreak{}unique\_\allowbreak{}hyperbolic\_\allowbreak{}orbit}
in
\leanfile{ABCFlow/HyperbolicWideUniqueness.lean}{HyperbolicWideUniqueness.lean}
\end{description}

\smallskip

\begin{description}
\tightlist
\item[Manuscript result]
Theorem B.3: core i, exact rectangle uniqueness
\item[Formal theorem or source]
\texttt{KAMCoreIOriginalBox.\allowbreak{}literal\_\allowbreak{}original\_\allowbreak{}rectangle\_\allowbreak{}unique}
in
\leanfile{ABCFlow/CoreIOriginalBoxStatement.lean}{CoreIOriginalBoxStatement.lean}
\end{description}

\smallskip

\begin{description}
\tightlist
\item[Manuscript result]
Theorem B.3: core ii, exact rectangle uniqueness
\item[Formal theorem or source]
\texttt{KAMCoreIIOriginalBox.\allowbreak{}literal\_\allowbreak{}original\_\allowbreak{}rectangle\_\allowbreak{}unique}
in
\leanfile{ABCFlow/CoreIIOriginalBoxStatement.lean}{CoreIIOriginalBoxStatement.lean}
\end{description}

\smallskip

\begin{description}
\tightlist
\item[Manuscript result]
Flux primitive and derivative conventions
\item[Formal theorem or source]
\leanfile{ABCFlow/KAMFluxPrimitiveJetBasis.lean}{KAMFluxPrimitiveJetBasis.lean}
and
\leanfile{ABCFlow/KAMFluxTensorFormulas.lean}{KAMFluxTensorFormulas.lean}
\end{description}

\smallskip

\begin{description}
\tightlist
\item[Manuscript result]
Oriented area normalization
\item[Formal theorem or source]
\leanfile{ABCFlow/OrientedEllipticBasis.lean}{OrientedEllipticBasis.lean}
\end{description}

\smallskip

\begin{description}
\tightlist
\item[Manuscript result]
Nonresonance bounds
\item[Formal theorem or source]
\leanfile{ABCFlow/KAMLiteralSpectralGaps.lean}{KAMLiteralSpectralGaps.lean}
\end{description}

\smallskip

\begin{description}
\tightlist
\item[Manuscript result]
Core i: twist and Theorem B.1 for the same core as its period and spectrum
\item[Formal theorem or source]
\texttt{KAM.\allowbreak{}CoreILiteralTwist.\allowbreak{}exists\_\allowbreak{}literal\_\allowbreak{}twist\_\allowbreak{}and\_\allowbreak{}physical\_\allowbreak{}families}
in
\leanfile{ABCFlow/KAMCoreILiteralTwist.lean}{KAMCoreILiteralTwist.lean}
\end{description}

\smallskip

\begin{description}
\tightlist
\item[Manuscript result]
Core ii: twist and Theorem B.1 for the same core as its period and
spectrum
\item[Formal theorem or source]
\texttt{KAM.\allowbreak{}CoreIILiteralTwist.\allowbreak{}exists\_\allowbreak{}literal\_\allowbreak{}twist\_\allowbreak{}and\_\allowbreak{}physical\_\allowbreak{}families}
in
\leanfile{ABCFlow/KAMCoreIILiteralTwist.lean}{KAMCoreIILiteralTwist.lean}
\end{description}

\smallskip

The final two theorems combine the orbit, analytic return neighborhood,
spectral data, literal twist interval, physical families and orbital
stability in one existence statement. Thus these conclusions all concern
the same certified orbit for each core.

\subsection{Heteroclinic manifolds, trajectories and angles}

Theorem C.1 is contained in the second release entry point. Its principal
source namespaces are \texttt{BankATorusTrajectories} for the 24 distinct
complete trajectories, \texttt{BankASymmetryArcs} for the affine group action,
\texttt{BankAUniformManifoldAngles} for the uniform short bound and lifted
manifold interpretation, and \texttt{BankASampleAngles} for the exact
sample values. Appendix~\ref{app-heteroclinic-data} gives the source
links and literal sample encodings.

\end{document}